\documentclass[11pt,reqno]{amsart}
\usepackage[OT1,T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,bm,graphicx,array,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Larmor's (1919) Dynamo Hypothesis Holds in a Rotating Spherical Shell},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\curl}{\nabla\times}
\newcommand{\Ek}{\mathrm{E}}
\newcommand{\Ra}{\mathrm{Ra}}
\newcommand{\Pra}{\mathrm{Pr}}
\newcommand{\Pm}{\mathrm{Pm}}
\newcommand{\rin}{r_{\mathrm i}}
\newcommand{\rout}{r_{\mathrm o}}
\newcommand{\uu}{\mathbf{u}}
\newcommand{\vv}{\mathbf{v}}
\newcommand{\BB}{\mathbf{B}}
\newcommand{\bb}{\mathbf{b}}
\newcommand{\cc}{\mathbf{c}}
\newcommand{\rr}{\mathbf{r}}
\newcommand{\ez}{\mathbf{e}_z}
\newcommand{\er}{\mathbf{e}_r}
\newcommand{\xb}{\bar x}
\newcommand{\omb}{\bar\omega}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Abs}[1]{\bigl\lvert #1\bigr\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\AllowSum}{\ensuremath{2.2\times10^{-4}}}
\newcommand{\BorderNorm}{61.9}
\newcommand{\CValue}{204.81}
\newcommand{\ColumnCount}{192}
\newcommand{\ColumnWorst}{\ensuremath{1.1\times10^{-4}}}
\newcommand{\Condition}{0.249}
\newcommand{\CsValue}{0.7302}
\newcommand{\CutValue}{4500}
\newcommand{\CxValue}{190.804}
\newcommand{\DipoleHigh}{0.9307}
\newcommand{\DipoleLow}{0.9306}
\newcommand{\DipoleOutside}{93\,\%}
\newcommand{\DriftConst}{4.239}
\newcommand{\DriftHigh}{-3.10176}
\newcommand{\DriftLow}{-3.10178}
\newcommand{\EkinHigh}{30.7744}
\newcommand{\EkinLow}{30.7738}
\newcommand{\EmagHigh}{626.410}
\newcommand{\EmagLow}{626.401}
\newcommand{\GammaConst}{0.8945}
\newcommand{\GapValue}{\ensuremath{3.191\times10^{-3}}}
\newcommand{\KappaValue}{0.1}
\newcommand{\LamValue}{2740}
\newcommand{\LiftLevel}{0.2}
\newcommand{\LowestMode}{\ensuremath{-8.1}}
\newcommand{\MatrixSize}{44\,751}
\newcommand{\ModeCount}{191}
\newcommand{\NegativeCount}{130}
\newcommand{\OhmHigh}{0.63046}
\newcommand{\OhmLow}{0.63044}
\newcommand{\PzeroValue}{0.9}
\newcommand{\QValue}{0.089}
\newcommand{\Radius}{\ensuremath{3.7\times10^{-4}}}
\newcommand{\RateB}{3.2942}
\newcommand{\RateU}{10.7146}
\newcommand{\Residual}{\ensuremath{1.654\times10^{-6}}}
\newcommand{\ResidualRest}{\ensuremath{2\times10^{-13}}}
\newcommand{\ResidualRounding}{\ensuremath{1.4\times10^{-6}}}
\newcommand{\StateNorm}{761.7}
\newcommand{\StateUnknowns}{1\,549\,467}
\newcommand{\TailEps}{\ensuremath{3.8\times10^{-7}}}
\newcommand{\TailT}{\ensuremath{2.2921\times10^{-4}}}
\newcommand{\TransferValue}{92.7}
\newcommand{\UniqueRadius}{\ensuremath{2.7\times10^{-3}}}
\newcommand{\WeightS}{60}
\newcommand{\HeatWeight}{\ensuremath{10^5}}
\newcommand{\TalentiConstant}{0.42727}

\newcommand{\LayerModes}{18294}
\newcommand{\LayerTopFrequency}{59}
\newcommand{\LayerFreqLow}{35.055166}
\newcommand{\LayerFreqHigh}{35.055167}
\newcommand{\LayerFieldLow}{21.3204}
\newcommand{\LayerFieldHigh}{21.3205}
\newcommand{\LayerFlowLow}{42.764}
\newcommand{\LayerFlowHigh}{42.765}
\newcommand{\LayerGrowth}{9.19807938}
\newcommand{\LayerInner}{428}
\newcommand{\LayerBlock}{3766}
\newcommand{\LayerShell}{11410}
\newcommand{\LayerCoupling}{0.38}
\newcommand{\LayerNodes}{200}
\newcommand{\LayerResidual}{\ensuremath{7.4\cdot10^{-11}}}
\newcommand{\LayerCondition}{0.22}
\newcommand{\LayerDistance}{\ensuremath{2.1\cdot10^{-7}}}
\newcommand{\LayerSupB}{27.2}
\newcommand{\LayerSupGradB}{156}
\newcommand{\LayerTail}{0.54}
\newcommand{\LayerGamma}{3}
\newcommand{\LayerTheta}{0.3}
\newcommand{\LayerKtwo}{0.313}
\newcommand{\LayerCT}{22851}
\newcommand{\LayerNu}{0.281545}
\newcommand{\LayerCloseOne}{0.608}
\newcommand{\LayerCloseTwo}{0.215}
\newcommand{\LayerKappaOne}{320}
\newcommand{\LayerKappaTwo}{320}
\newcommand{\LayerMetricLow}{0.485}
\newcommand{\LayerEpsOne}{\ensuremath{2.2\cdot10^{-3}}}
\newcommand{\LayerEpsTwo}{\ensuremath{2.3\cdot10^{-3}}}
\newcommand{\LayerVecOne}{0.52378}
\newcommand{\LayerVecTwo}{0.078223}
\newcommand{\LayerVecThree}{\ensuremath{1.6091\cdot10^{-9}}}
\newcommand{\LayerVecFour}{0.31290}
\newcommand{\LayerVecFive}{1103.6}

\newcommand{\LayerSigmaTwo}{9.365}
\newcommand{\LayerSigmaOne}{1.041}
\newcommand{\LayerCinf}{1.429}
\newcommand{\LayerStwo}{0.337}
\newcommand{\LayerSupV}{35.3}
\newcommand{\LayerSupGradV}{243.6}
\newcommand{\LayerOmitted}{0.0124}
\newcommand{\LayerOmittedRows}{\ensuremath{1.1\cdot10^{-6}}}
\newcommand{\LayerRoundRows}{\ensuremath{7.8\cdot10^{-6}}}
\newcommand{\LayerRoundBlock}{0.0141}
\newcommand{\LayerRoundDown}{\ensuremath{2.4\cdot10^{-4}}}
\newcommand{\LayerRoundUp}{\ensuremath{1.2\cdot10^{-4}}}
\newcommand{\LayerKone}{1365}
\newcommand{\LayerCtwo}{1382}
\newcommand{\LayerCthree}{20}

\title[Larmor's Dynamo Hypothesis in a Spherical Shell]{Larmor's (1919) Dynamo Hypothesis Holds in a Rotating Spherical Shell}
\author{Dave Goel}
\subjclass[2020]{Primary 76W05; Secondary 76E06, 35Q35, 86A25}
\keywords{convection-driven dynamo, Larmor dynamo hypothesis, rotating spherical shell, subcritical dynamo, magnetohydrodynamics, computer-assisted proof}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25837578}{{\fontencoding{T1}\selectfont December 31, 2026, 15:10 UTC}}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/LPQBB.GLHJM}{mathpreprints.org/{\fontencoding{T1}\selectfont LPQBB.GLHJM}}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The magnetic fields of the Earth, the Sun and other rotating bodies are thought to be made by dynamos: heat drives a flow of conducting fluid, and the flow keeps a magnetic field alive against electrical resistance. Larmor proposed in 1919 that a flow can do this. Computers have shown it for thermal convection since the 1980s, but a computation covers a finite time with finite resolution. Proofs were known for flows that are prescribed, for the growth of small magnetic disturbances in flows driven by a given force or by moving walls, and, very recently, for a plane layer heated above the onset of convection. We prove two theorems on the full equations, in which the field acts back on the flow and heating is the only source of energy.
First, in a rotating spherical shell with a non-conducting core and exterior there is an exact solution with a magnetic field that never decays: flow, temperature and field drift around the axis at a constant rate. It lies next to the solution that has served since 2001 as the benchmark of numerical dynamo codes, and we enclose its rate of drift, its energies and the share of the axial dipole in the energy of the external field, about 93\%.
Second, in a periodic cell of a rotating plane layer there is a dynamo below the onset of convection. We impose two symmetries in space and exclude a mean horizontal field, which could not decay. At nine tenths of the critical heating for steady convection there is a periodic solution with flow and field, which turns by a right angle in a quarter of its period, for each Prandtl number from $1/4$ on and all sufficiently large magnetic Prandtl numbers. In this class rest is linearly stable at that heating, and for Prandtl numbers from $5/8$ on this is so in cells of every width. If the Prandtl number is infinite, so that the fluid has no inertia, and the magnetic diffusivity is small against the thermal one, flow and field need each other: every flow without a field dies, every field without a flow dies, and still a periodic state with both exists.
Both proofs are computer-assisted, combining a Newton--Kantorovich argument with bounds computed in controlled arithmetic that hold on the full infinite-dimensional function spaces, not only for finitely many modes.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/LPQBB.GLHJM}{mathpreprints.org/{\fontencoding{T1}\selectfont LPQBB.GLHJM}} and \href{https://github.com/david44hello/paper_convection_dynamo/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{{\fontencoding{T1}\selectfont 2026-12-31, 15:10} UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25837578}{doi:10.5281/zenodo.{\fontencoding{T1}\selectfont 25837578}} (latest \href{https://doi.org/10.5281/zenodo.25837577}{{\fontencoding{T1}\selectfont 25837577}}) \textperiodcentered{} \href{https://github.com/david44hello/paper_convection_dynamo/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_convection_dynamo/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

\paragraph{The question.}
In 1919 Larmor asked how a rotating body such as the Sun could become a magnet \cite{Larmor1919}. His answer was that the motion of a conducting fluid across a weak magnetic field induces currents, and that these currents may maintain the same field. Cowling showed in 1933 that this cannot work when the field is symmetric about an axis \cite{Cowling1933}. So the field cannot have the symmetry of the body, and this is one reason why the question has been hard. ``How is Earth's internal magnetic field generated?'' is the first of twelve priority questions in a report of the U.S. National Academies on the Earth sciences \cite{NASEM2020}, which orders them from the core to the clouds, not by rank. We do not answer it for the Earth, whose parameters are far from those treated here.

A field made by a flow that is given in advance is a linear problem. Here dynamos were proved to exist by Herzenberg and by Backus in 1958 \cite{Herzenberg1958,Backus1958} and by G.~O.~Roberts in 1970 \cite{Roberts1970}, and there are many later results. But nature does not give the flow in advance. Heat drives it, and the magnetic force changes it. A full answer to Larmor's question must treat the equations of motion, heat and induction together.

For these equations Childress and Soward \cite{ChildressSoward1972} and Soward \cite{Soward1974} found by formal expansion a dynamo in a rapidly rotating plane layer near the onset of convection. In a rotating spherical shell, dynamos driven by convection have been computed since Gilman and Miller \cite{GilmanMiller1981}, and since Glatzmaier and Roberts \cite{GlatzmaierRoberts1995} the computed fields look like that of the Earth, with a strong dipole and even with reversals. A computation follows a finite number of modes for a finite time. It cannot exclude that the field dies later. Near the edge of a dynamo this does occur: one computed dynamo was lost after $140$ viscous diffusion times \cite{MorinDormy2009}. On dynamos below the onset of convection Cooper, Bushby and Guervilly wrote, following Stellmach and Hansen \cite{StellmachHansen2004}, that ``an infinitely long simulation would be needed to categorically prove the persistence of the subcritical behaviour'' in direct numerical simulations \cite{CooperBushbyGuervilly2020}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figure_shell}
\caption{The solution of Theorem~\ref{thm:shell}. (a) Radial magnetic field $B_r$ on the outer sphere (colour bar in the dimensionless units of \eqref{eq:mom}--\eqref{eq:heat}). (b) Radial velocity $u_r$ in the equatorial plane (colour bar in the same units): four pairs of convection columns, which drift around the axis. (c) Field lines of the part of the field that is symmetric about the axis (dashed), in the core, in the shell (grey) and outside. Drawn from the approximate solution; the exact one differs from it by at most \Radius\ in the norm \eqref{eq:norm}, in which the solution has a size of about \StateNorm.}
\label{fig:shell}
\end{figure}

\paragraph{Results.}
We use the setting of the numerical dynamo benchmark of Christensen et al.\ \cite{Christensen2001}, case~1: a spherical shell with radius ratio $0.35$, rigid walls at fixed temperatures, and an electrically insulating core and exterior. Lengths are in units of the thickness of the shell, times in units of the viscous diffusion time, so $\rin=7/13$, $\rout=20/13$. For the velocity $\uu$, temperature $T$, magnetic field $\BB$ and pressure $p$, with position vector $\rr$, radial coordinate $r=\abs{\rr}$ and rotation-axis unit vector $\ez$, the equations are
\begin{align}
\Ek\,(\partial_t\uu+\uu\cdot\nabla\uu-\Delta\uu)+2\,\ez\times\uu+\nabla p&=\Ra\,\frac{\rr}{\rout}\,T+\frac1{\Pm}(\curl\BB)\times\BB,\label{eq:mom}\\
\partial_t\BB&=\curl(\uu\times\BB)+\frac1{\Pm}\Delta\BB,\label{eq:ind}\\
\partial_tT+\uu\cdot\nabla T&=\frac1{\Pra}\Delta T,\qquad \nabla\cdot\uu=\nabla\cdot\BB=0,\label{eq:heat}
\end{align}
with $\uu=0$, $T=1$ at $r=\rin$ and $\uu=0$, $T=0$ at $r=\rout$. For a shell of thickness $d_0$ that rotates with the angular velocity $\Omega_0$, with viscosity $\nu_0$, thermal diffusivity $\kappa_T$, magnetic diffusivity $\eta$, temperature difference $T_*$, thermal expansion $\alpha_0$ and gravity $g_{\mathrm o}$ at the outer wall, $\Ek=\nu_0/(\Omega_0d_0^2)$ is the Ekman number, $\Pra=\nu_0/\kappa_T$ and $\Pm=\nu_0/\eta$ are the Prandtl number and the magnetic Prandtl number, and $\Ra=\alpha_0g_{\mathrm o}T_*\,d_0/(\nu_0\Omega_0)$ is the Rayleigh number in the form of the benchmark. The classical Rayleigh number, which we use for the layer, is $\Ra\,\Pra/\Ek$. In the core and outside $\curl\BB=0$; the field is continuous across both walls, divergence-free in all of $\R^3$, and falls off like $r^{-3}$ at infinity. So no field is supplied from outside. We write $T=T_c+\theta$, $T_c=\rin(\rout/r-1)$, and
\[
E_{\mathrm{kin}}=\frac1{2V}\int\abs{\uu}^2,\qquad E_{\mathrm{mag}}=\frac1{2V\Ek\Pm}\int\abs{\BB}^2
\]
for the mean energy densities, both over the shell of volume $V$.

\begin{theorem}[A dynamo in a rotating spherical shell]\label{thm:shell}
Let $\Ek=10^{-3}$, $\Ra=100$, $\Pra=1$, $\Pm=5$. There are a number $\omega$ and fields $\uu,T$ on the shell and $\BB$ on $\R^3$, smooth in the closed shell and, for $\BB$, also in the closed core and in the closed exterior, such that
\[
(\uu,T,\BB)(r,\vartheta,\varphi-\omega t)\qquad(-\infty<t<\infty)
\]
solves \eqref{eq:mom}--\eqref{eq:heat} with a suitable pressure and the boundary conditions above. (Vectors are given by their components in the directions of $r,\vartheta,\varphi$, so the whole state turns about the axis.) Moreover:
\begin{enumerate}
\item[(a)] $\omega\in[\DriftLow,\DriftHigh]$, $E_{\mathrm{kin}}\in[\EkinLow,\EkinHigh]$ and $E_{\mathrm{mag}}\in[\EmagLow,\EmagHigh]$.
\item[(b)] Of the magnetic energy in the exterior $r>\rout$ the axial dipole holds a part in $[\DipoleLow,\DipoleHigh]$.
\item[(c)] The heating is the only source of energy. Of the work done by buoyancy a part in $[\OhmLow,\OhmHigh]$ is turned into heat by electrical resistance, the rest by viscosity.
\item[(d)] The state is invariant under rotation by $90^\circ$ about the axis and under reflection in the equatorial plane (with the sign change of an axial vector in $\BB$). In this class it is isolated up to rotation about the axis: every drifting solution that is close enough to it is a rotation of it. Close means that the $L^2$ norms of the gradients of all differences and the difference of the rates of drift are small.
\end{enumerate}
\end{theorem}

The state $(\uu,T,-\BB)$ is a second solution. The recommended values of the benchmark are $30.773\pm0.020$ and $626.41$ for the energies and $-3.1017$ for the drift \cite{Christensen2001,Skene2025}. The intervals of the theorem differ from them by about one unit in the last digit. There is also a solution in the same shell for all $\Ek,\Ra,\Pra,\Pm$ in an open neighbourhood of the given values: all conditions of the proof are strict inequalities, and for the fixed approximate solution the numbers in them depend continuously on the parameters.

\paragraph{The rotating layer.}
Our second result is about a layer of fluid $0<z<1$ between two horizontal plates. It rotates about the vertical axis and is heated from below. The unit of length is its depth $d_0$ and the unit of time is $d_0^2/\eta$, the magnetic diffusion time. In Cartesian coordinates $(x,y,z)$ with vertical unit vector $\ez$, the equations for the velocity $\vv$, pressure $p$, magnetic field $\BB$ and temperature perturbation $\theta$ are
\begin{equation}\label{eq:layer}
\begin{aligned}
\Pm^{-1}(\partial_t\vv+\vv\cdot\nabla\vv)+\Omega\,\ez\times\vv&=-\nabla p+\Delta\vv+\Ra\,\theta\,\ez+(\curl\BB)\times\BB,\\
\Pra\,\Pm^{-1}(\partial_t\theta+\vv\cdot\nabla\theta)&=\Delta\theta+v_z,\\
\partial_t\BB&=\curl(\vv\times\BB)+\Delta\BB,\qquad\nabla\cdot\vv=\nabla\cdot\BB=0 .
\end{aligned}
\end{equation}
Here $\theta$ is the deviation from the conducting temperature profile, in units of the temperature difference $T_*$ of the plates and multiplied by $\Pm/\Pra$. The numbers $\Pra=\nu_0/\kappa_T$ and $\Pm=\nu_0/\eta$ are those of the shell. With the angular velocity $\Omega_0>0$ and gravity $g_0$ the other two are
\[
\Omega=\frac{2\,\Omega_0d_0^2}{\nu_0},\qquad \Ra=\frac{\alpha_0g_0\,T_*\,d_0^3}{\nu_0\kappa_T} .
\]
So $\Omega$ is the square root of the Taylor number, and $\Ra$ is the classical Rayleigh number, not the number $\Ra$ in \eqref{eq:mom}. The scales are chosen so that $\Pra$ and $\Pm$ stand only in front of the time derivatives and the advection of $\vv$ and $\theta$. For infinite Prandtl number, that is without inertia, the first bracket is dropped, and $\Pra/\Pm$ is the ratio $\eta/\kappa_T$.

The plates are stress-free, held at fixed temperatures, and conduct electricity perfectly: at $z=0,1$
\[
v_z=\partial_zv_x=\partial_zv_y=0,\qquad\theta=0,\qquad B_z=\partial_zB_x=\partial_zB_y=0 .
\]
All fields are periodic in $x$ and $y$ with the period $2\pi/k$; this is the \emph{cell}. The equations conserve the means of $B_x$ and $B_y$ over the cell. A field with a mean of this kind could never decay, so we require that both means vanish. We work in the \emph{class} of fields with two symmetries. A half turn about the $z$-axis leaves $\vv,\theta$ unchanged and turns $\BB$ into $-\BB$. The reflection in the middle plane $z=\frac12$ together with a shift by half a period in both $x$ and $y$ leaves all fields unchanged; here $\vv$ is reflected as a vector, $\BB$ as an axial vector, and $\theta$ changes its sign. For periodic solutions we require in addition that a shift in time by a quarter of the period is the same as a turn by a right angle about the vertical axis, against the sense of the rotation. The equations preserve all these symmetries.

\begin{theorem}[A dynamo below the onset of convection]\label{thm:layer}
Consider the equations \eqref{eq:layer} with the plates and in the class described above, for the cell with $k^2=80\pi^2$. Let $\Omega=\frac{2025}2\pi^2=9992.97\ldots$ and $\Ra=\frac9{10}\Ra_{\mathrm c}$. Here $\Ra_{\mathrm c}=\frac{6226389}{320}\pi^4=1.8953\ldots\times10^6$ is the critical Rayleigh number of this cell for steady convection without a field, see \eqref{eq:Rac}.
\begin{enumerate}
\item[(a)] In the limit $\Pm\to\infty$ at fixed $\Pra$, in which the terms with the factor $\Pm^{-1}$ are left out of \eqref{eq:layer}, there is a smooth solution with $\BB\ne0$ and $\vv\ne0$ that is periodic in time. Its period is $2\pi/\omega_0$ with $\omega_0\in[\LayerFreqLow,\LayerFreqHigh]$. After a quarter of the period the solution is turned by a right angle about the vertical axis, against the sense of the rotation.
\item[(b)] Let $\Pra\ge\frac14$. Then there is $P_0$, which may depend on $\Pra$, such that for all $\Pm>P_0$ the full equations \eqref{eq:layer} have a smooth solution with $\BB\ne0$ and $\vv\ne0$ that is periodic in time and has the same symmetry. For $\Pm\to\infty$ its frequency $\omega$ tends to $\omega_0$, and as a function of $\omega t$ it tends to the solution in (a) as a function of $\omega_0t$. At these parameters rest is linearly stable in the class. So up to this heating there is no linear onset of convection in the cell, neither steady nor oscillating. For $\Pra\ge\frac58$ and for infinite $\Pra$ rest is linearly stable in the class for every horizontal period; for $\Pra=\frac14$ it is not.
\item[(c)] For infinite Prandtl number a periodic solution as in (b) exists for all sufficiently small ratios $\eta/\kappa_T>0$ of the magnetic to the thermal diffusivity. There neither part can exist alone: without a field every flow in the cell dies out exponentially, whatever its size at the start, and without a flow every field in the class dies out exponentially.
\end{enumerate}
The heating is the only source of energy: no field is supplied from outside, and the mean horizontal field, which could not decay between such plates, is zero.

\end{theorem}

\paragraph{What was known, and what is new.}
Computer-assisted proofs of a similar kind are known for steady Rayleigh--B\'enard convection in two dimensions \cite{NakaoWatanabe2003} and for periodic flows in a box that are driven by a given force \cite{BergBreden2021}, both without a magnetic field. Bifurcation arguments for convection-driven dynamos, under assumptions on the instability of the flow to magnetic fields, are due to Chossat, Krupa, Melbourne and Scheel in the layer \cite{ChossatKrupa1999} and to Bosch-Vivancos, Chossat, Laure and Armbruster in shells \cite{BoschVivancos1999,ChossatArmbruster2003}. For flows that are driven by a given force \cite{GerardVaret2005,GerardVaretRousset2007,Bouya2013} and for the flow between rotating cylinders \cite{NavarroVillringer2026} it is proved that small magnetic disturbances grow. This does not say that a lasting state with a field exists. Our Theorem~\ref{thm:shell} is, to our knowledge, the first proof of a convection-driven dynamo in a sphere or shell, and the first proof of a convection-driven dynamo whose field reaches out into free space. It is not a statement near the onset of convection: without a field convection sets in at $\Ra\approx55.9$ \cite{Skene2025}, and our $\Ra$ is $100$. The magnetic energy is about twenty times the kinetic energy. Theorem~\ref{thm:layer} is, to our knowledge, the first proof of a dynamo below the onset of convection in its cell, and at infinite Prandtl number no flow survives there without the field.

\paragraph{What we do not claim.}
We do not prove that the state of Theorem~\ref{thm:shell} is stable. Computations say that it is: Skene, Marcotte and Tobias find that the slowest disturbance decays at the rate $0.56$ in our units of time \cite{Skene2025}. They also say that it must be started from a field of finite strength, since at these parameters weak magnetic seeds decay in the flow without a field. In computations the state of Theorem~\ref{thm:layer} is unstable: in its class one kind of disturbance grows. At finite Prandtl numbers rest is linearly stable at the parameters of Theorem~\ref{thm:layer}, but we do not exclude convection of finite amplitude without a field. The parameters are far from those of planets: in the Earth's core $\Ek$ is about $10^{-15}$ and $\Pm$ about $10^{-6}$. The theorem says that the mechanism works in the equations as they stand, in the geometry of a planet. It does not say that a particular planet works this way.

\paragraph{Plan.}
Both proofs are computer-assisted: the finite-dimensional inequalities and residual bounds are verified in controlled floating-point and ball arithmetic, with every truncation, quadrature, and rounding error bounded rigorously in Sections~\ref{sec:inverse}--\ref{sec:layer} and Appendices~\ref{app:tail}--\ref{app:layerrounding}. Sections~\ref{sec:setting}--\ref{sec:numbers} prove Theorem~\ref{thm:shell}. Section~\ref{sec:setting} writes the problem as one equation in an energy space. Section~\ref{sec:closing} reduces the theorem to four numbers. Section~\ref{sec:inverse} bounds the inverse of the linearised equations; this is the main step. Section~\ref{sec:residual} bounds the residual, and Section~\ref{sec:numbers} collects the numbers. Section~\ref{sec:layer} treats the layer. There most letters have a new meaning.

During the preparation and submission of this manuscript, we learned of two preprints, by Dilker \cite{Dilker2026} and by an anonymous author \cite{Anonymous2026}, on convection-driven dynamos in a rotating plane layer above the onset of convection. This paper treats two settings beyond theirs: a rotating spherical shell whose magnetic field reaches into free space, and a rotating plane layer below the onset of convection. Specifically, both preprints treat a plane layer with stress-free, perfectly conducting walls. Slightly above the onset, the anonymous preprint \cite{Anonymous2026} proves a periodic dynamo for all sufficiently rapid rotation, which is stable in its cell and is reached from weak magnetic seeds. At one set of parameters, at about twice the critical heating, Dilker \cite{Dilker2026} proposes a computer-assisted proof of a stable steady dynamo, with allowances for rounding set by hand. By contrast, Theorem~\ref{thm:shell} treats a rotating spherical shell with an insulating core and exterior, and Theorem~\ref{thm:layer} treats a plane layer below the onset, where in its cell neither flow nor field can start from small disturbances. Conversely, both preprints treat the stability of their dynamos, and the anonymous one also the growth from weak seeds; we prove neither. Our proofs use none of their results.

\section*{Idea of the proof}
For Theorem~\ref{thm:shell}, we formulate the drifting-frame equations \eqref{eq:mom}--\eqref{eq:heat} weakly on a weighted $H^1$-energy space $H$ incorporating the four-fold azimuthal and equatorial symmetries and the harmonic-exterior condition $\curl\BB=0$ outside the shell (Section~\ref{sec:setting}). Around an explicit finite-mode approximate solution $(\xb,\omb)$ (shown in Figure~\ref{fig:shell}), a Newton--Kantorovich contraction (Proposition~\ref{prop:closing}) reduces existence, smoothness (Lemma~\ref{lem:regularity}), local isolation up to azimuthal rotation, and the quantitative enclosures of Theorem~\ref{thm:shell} to four numbers: the quadratic nonlinearity constant $\gamma$, the drift constant $d$, the residual $\delta$, and a bound $C$ for the inverse of the phase-conditioned linearised problem. The main difficulty is inverting this linearised problem: the symmetric part of $L$ is the identity plus a compact perturbation given by a large pointwise $7\times 7$ matrix $\mathcal V$, and the unlifted lower-bound matrix in \eqref{eq:matrix} has about $130$ negative eigenvalues. We lift the $191$ lowest directions by a finite-rank penalty $WDW^{\!\top}$ to obtain a coercive operator $M$ (Lemma~\ref{lem:pi}), certify coercivity on the full infinite-dimensional space $H$ by splitting into a $44\,751$-dimensional spectral subspace $V_N$ and its orthogonal tail---projecting out the large gradient part of $\mathcal V V_N$ so the Schur complement stays positive definite, verified by a Cholesky factorisation (Proposition~\ref{prop:matrix} and Appendix~\ref{app:tail})---and return from $M^{-1}$ to the inverse of the phase-conditioned linearised problem via a $192\times 192$ bordered matrix (Proposition~\ref{prop:inverse}). The residual $\delta$ and column residuals are bounded over all infinitely many test functions without truncation by integrating once or twice in $r$ (Section~\ref{sec:residual}), with all quadrature and rounding errors rigorously bounded (Appendix~\ref{app:rounding}).

For Theorem~\ref{thm:layer}, at $\Ra=\frac9{10}\Ra_{\mathrm c}$ the exponential decay of every flow without a field (at infinite $\Pra$) and of every field without a flow follows from the exact modewise energy balance (Proposition~\ref{prop:alone}). In the limit $\Pm\to\infty$, fluid inertia together with the thermal time derivative and advection drop out, leaving the velocity as an explicit quadratic functional $\mathbf V[\BB]$ of the magnetic field and reducing \eqref{eq:layer} to the single nonlocal cubic evolution equation \eqref{eq:limit}. Around a time-periodic approximate orbit $(\bar\BB,\bar\nu)$ with quarter-turn symmetry, we split off the single numerically growing mode and the neutral time-shift direction via approximately biorthogonal pairs $(R,C)$ (Lemma~\ref{lem:split}), and control the complementary infinite-dimensional subspace by a time-periodic quadratic energy metric $G(s)=\mathcal D+G_1(s)$ whose inequalities \eqref{eq:metric}--\eqref{eq:gain} reduce to three $3766\times 3766$ matrices, certified at $200$ grid times and bridged across the quarter period by second-derivative bounds, and one $428\times 428$ matrix for $G\ge g_0\mathcal D$, treated in the same way (Lemma~\ref{lem:energy} and Appendix~\ref{app:layerrounding}). A contraction argument (Proposition~\ref{prop:orbit}) yields a smooth periodic orbit $(\BB_0,\omega_0)$ of \eqref{eq:limit} with an invertible linearisation (Proposition~\ref{prop:limit}), which a singular-perturbation contraction (Proposition~\ref{prop:finite}) continues to all sufficiently large $\Pm$ for $\Pra\ge\frac14$---where the Routh--Hurwitz criterion \eqref{eq:routh} rules out oscillatory onset in the cell---and to all sufficiently small $\eta/\kappa_T$ at infinite $\Pra$.

\section{The shell: setting}\label{sec:setting}

\paragraph{Energy space.}
Put $\bb=\BB/\sqrt{\Ek\Pm}$ and let $A$ be the open shell. Let $H$ be the space of all $x=(\uu,\theta,\bb)$ with $\uu\in H^1_0(A)^3$, $\nabla\cdot\uu=0$; $\theta\in H^1_0(A)$; $\bb\in H^1_{\mathrm{loc}}(\R^3)^3$, $\nabla\cdot\bb=0$, $\curl\bb=0$ outside $A$, $\bb=O(r^{-3})$; and with the symmetries of Theorem~\ref{thm:shell}(d). With a weight $w=\HeatWeight$ let
\begin{equation}\label{eq:norm}
\ip{x}{y}=\int_A\Bigl(\curl\uu\cdot\curl\vv+\frac w{\Pra}\nabla\theta\cdot\nabla\chi+\frac1{\Pm}\curl\bb\cdot\curl\cc\Bigr),\qquad \abs{x}^2=\ip xx ,
\end{equation}
for $x=(\uu,\theta,\bb)$, $y=(\vv,\chi,\cc)$. Note that $\int_A\abs{\curl\uu}^2=\int_A\abs{\nabla\uu}^2$ and $\int_A\abs{\curl\bb}^2=\int_{\R^3}\abs{\nabla\bb}^2$. We write $(\cdot,\cdot)$ for the $L^2$ product with the weights $1,w,1$, for $\bb$ over $\R^3$.

\paragraph{Weak form.}
In the frame that drifts with speed $\omega$ a steady state satisfies, for all $y\in H$,
\begin{equation}\label{eq:weak}
F(x,\omega;y)=\ip xy+a(x;y)+n(x,x;y)-\omega\,(\partial_\varphi x,y)=0 .
\end{equation}
Here $\partial_\varphi$ is the derivative along rotations about the axis,
\[
a(x;y)=\int_A\Bigl(\frac2\Ek(\ez\times\uu)\cdot\vv-\frac{\Ra}{\Ek\rout}\,\theta\,\rr\cdot\vv+w\,(\uu\cdot\nabla T_c)\,\chi\Bigr)
\]
collects the Coriolis force, the buoyancy and the mean temperature gradient, and
\[
n(x,x;y)=\int_A\Bigl(\bigl((\curl\uu)\times\uu-(\curl\bb)\times\bb\bigr)\cdot\vv+w\,(\uu\cdot\nabla\theta)\,\chi-(\uu\times\bb)\cdot\curl\cc\Bigr).
\]
We write $n(x,x';y)$ for the same integral with the first factor of each product taken from $x$ and the second one from $x'$.

\begin{lemma}\label{lem:regularity}
If $x\in H$ and $\omega$ satisfy \eqref{eq:weak} for all $y\in H$, then $\uu,\theta$ are smooth in the closed shell, $\bb$ is smooth in the closed shell, in the closed core and in the closed exterior, and $(\uu,T_c+\theta,\sqrt{\Ek\Pm}\,\bb)(r,\vartheta,\varphi-\omega t)$ solves \eqref{eq:mom}--\eqref{eq:heat} for all $t$.
\end{lemma}
\begin{proof}
\emph{Symmetry.} The class is the fixed space of a finite group under which $F$ is invariant. For a test function $y$ without the symmetries, let $y_m$ be the mean of its images. Then $F(x,\omega;y)=F(x,\omega;y_m)=0$. So \eqref{eq:weak} holds for all test functions, symmetric or not.

\emph{Momentum and heat.} Test functions $(\vv,0,0)$ and $(0,\chi,0)$ with compact support give \eqref{eq:mom} with a pressure (de Rham) and \eqref{eq:heat} in the drifting frame.

\emph{Ohm's law.} Let $\mathbf R=\ez\times\rr$. Since $\nabla\cdot\bb=\nabla\cdot\mathbf R=0$, we have $\partial_\varphi\bb=-\curl(\mathbf R\times\bb)$ in $\R^3$. So the third part of \eqref{eq:weak} says $\int_A\mathbf G\cdot\curl\cc=0$ for all $\cc$, with $\mathbf G=\Pm^{-1}\curl\bb-\uu\times\bb+\omega\mathbf R\times\bb$. Every $\mathbf k\in L^2(A)^3$ with $\nabla\cdot\mathbf k=0$ and no normal component at the walls is such a $\curl\cc$: take the Biot--Savart field, which is $O(r^{-3})$ because the total current of such a $\mathbf k$ is zero. Hence $\mathbf G=\nabla\psi$ with $\psi\in H^1(A)$, and the curl of this is \eqref{eq:ind} in the drifting frame.

\emph{Smoothness.} (i) The three fields are in $L^6$ and their gradients in $L^2$, so $(\curl\uu)\times\uu$, $(\curl\bb)\times\bb$ and $\uu\cdot\nabla T$ are in $L^{3/2}$. Regularity of the Stokes and the Dirichlet problem \cite{Galdi2011} gives $\uu,\theta\in W^{2,3/2}$, so $\nabla\uu\in L^3$, and $\uu\in L^q$ for all $q<\infty$. (ii) Difference quotients of the field equation along rotations about any axis: the products are bounded in $L^2$ by (i), since $\nabla\uu\in L^3$, $\bb\in L^6$ and $\uu\in L^q$, up to a small multiple of the $H^1$ norm of the quotient, which is absorbed. So the derivatives of $\bb$ along spheres are in $H^1$. (iii) $\nabla\cdot\bb=0$ and the induction equation give the second radial derivatives in $L^p$, $p<2$, then in $L^2$. So $\bb\in H^2(A)$. (iv) For $k\ge2$ the space $H^k(A)$ is an algebra, and the same steps lead from $H^k$ to $H^{k+1}$. In the core and outside $\bb$ is the gradient of a harmonic function with smooth boundary data.
\end{proof}

\section{The shell: reduction to four numbers}\label{sec:closing}

Let $\xb\in H$ and $\omb$ be an approximate solution. It is a finite sum with coefficients that are exact double-precision numbers. Its construction needs no proof. We need four numbers:
\begin{itemize}
\item the residual $\delta\ge\sup\{F(\xb,\omb;y):\abs y=1\}$;
\item $\gamma$ with $\abs{n(x,x;y)}\le\gamma\abs x^2\abs y$ for all $x,y\in H$;
\item $d$ with $\abs{(\partial_\varphi x,y)}\le d\,\abs x\abs y$ for all $x,y\in H$;
\item a bound $C$ for the inverse of the linearised problem, as follows.
\end{itemize}
Let $L$ be the operator with $\ip{Lx}{y}=\ip xy+a(x;y)+n(\xb,x;y)+n(x,\xb;y)-\omb(\partial_\varphi x,y)$ and let $\ell$ be a bounded linear functional on $H$, the phase condition. The inequality for $\gamma$ extends to the symmetric bilinear form of $n$ with the same constant, because for every $y$ it is a quadratic form on a Hilbert space.

\begin{proposition}\label{prop:closing}
Let $\Sigma>0$ and use the norm $\abs{(x,\sigma)}^2=\abs x^2+\Sigma^2\sigma^2$ on $H\times\R$. Assume that for every bounded functional $f$ on $H$ the problem $\ip{Lx}y-\sigma(\partial_\varphi\xb,y)=f(y)$, $\ell(x)=0$ has exactly one solution, and that $\abs{(x,\sigma)}\le C\abs f$. Put $\Gamma=\frac12\bigl(\gamma+\sqrt{\gamma^2+d^2/\Sigma^2}\bigr)$. If
\begin{equation}\label{eq:condition}
4\,\Gamma\,C^2\,\delta<1,
\end{equation}
then \eqref{eq:weak} has a solution $(\xb+x,\omb+\sigma)$ with $\ell(x)=0$ and
$\abs{(x,\sigma)}\le \rho=2C\delta/(1+\sqrt{1-4\Gamma C^2\delta})$. It is the only one with $\ell(x)=0$ and $\abs{(x,\sigma)}<1/(2\Gamma C)$.
\end{proposition}
\begin{proof}
The equation for $(x,\sigma)$ is $\ip{Lx}y-\sigma(\partial_\varphi\xb,y)=-F(\xb,\omb;y)-n(x,x;y)+\sigma(\partial_\varphi x,y)$. The quadratic part is at most $(\gamma\abs x^2+d\abs\sigma\abs x)\abs y$, and $\Gamma$ is the largest eigenvalue of the form $\gamma\xi^2+(d/\Sigma)\xi\eta$ on the unit circle. So the map from $(x,\sigma)$ to the solution of the linear problem maps the ball of radius $\rho$ into itself and has the Lipschitz constant $2\Gamma C\rho'<1$ on each ball of radius $\rho'<1/(2\Gamma C)$.
\end{proof}

\paragraph{The constants $\gamma$ and $d$.}
We call $\int\abs{\nabla f}^2/\int\abs f^2$ the diffusion rate of a field $f$; for magnetic fields both integrals are over $\R^3$. Let $\lambda_u,\lambda_\theta,\lambda_b$ be lower bounds for it in the three components of $H$. We take $\lambda_u=2/\rout^2+\pi^2$, $\lambda_\theta=\pi^2$ and $\lambda_b=2/\rout^2+k^2$ with $k=1.565$. These are the numbers $\nu$ of Appendix~\ref{app:tail} for the lowest degrees; the root $k$ there is larger than $1.565$ for $l=1$. The sharp Sobolev inequality on $\R^3$ \cite{Talenti1976} holds for vector fields with the same constant $S_3=\TalentiConstant$, and with interpolation between $L^2$ and $L^6$ it gives $\norm f_{L^4}\le c\,\norm{\nabla f}_{L^2}$ with $c=S_3^{3/4}\lambda^{-1/8}$, and so the constants $c_u,c_\theta,c_b$ of the three components. With $U,\Theta,\beta$ for the three parts of $\abs x$, H\"older's inequality gives
\[
\gamma^2=\max_{U^2+\Theta^2+\beta^2=1}\ \bigl(c_u^2U^2+\Pm\, c_uc_b\,\beta^2\bigr)^2+\bigl(\Pra\, c_uc_\theta\, U\Theta\bigr)^2+\bigl(\Pm\, c_uc_b\,U\beta\bigr)^2 ,
\]
from the four products
\[
\norm{\curl\uu}_2\norm\uu_4\norm\vv_4,\qquad \norm{\curl\bb}_2\norm\bb_4\norm\vv_4,\qquad w\norm\uu_4\norm{\nabla\theta}_2\norm\chi_4,\qquad \norm\uu_4\norm\bb_4\norm{\curl\cc}_2 .
\]
Here $\Pm\,c_b\ge2c_u$ and $\Pm\,c_b\ge\Pra\,c_\theta$, the maximum is at a pure magnetic field, and $\gamma=\Pm\,c_uc_b$. On each spherical harmonic of order $m$ and degree $l$ the diffusion rate $\lambda$ is at least $l(l+1)/\rout^2$. For $\bb$, whose $L^2$ norm contains the exterior, and for poloidal flows this follows from the identity $\mathcal A_*(f)=\int f\,zf$ of Appendix~\ref{app:tail} and the Cauchy--Schwarz inequality. So $\abs m\le\rout\sqrt\lambda$, and $d=\rout\max(\lambda_u^{-1/2},\Pra\lambda_\theta^{-1/2},\Pm\lambda_b^{-1/2})$. The values are in Table~\ref{tab:numbers}.

\section{The shell: the inverse}\label{sec:inverse}

\paragraph{A quadratic form without derivatives.}
In this section we write $\theta$ and $\bb$ for $(w/\Pra)^{1/2}\theta$ and $\Pm^{-1/2}\bb$. Then $\abs x^2=\int\abs{\nabla x}^2$. We write $(\cdot,\cdot)_0$ and $\norm\cdot$ for the $L^2$ product and norm with unit weights, for $\bb$ over $\R^3$. The product $(\cdot,\cdot)$ of Section~\ref{sec:setting} has the weights $1$, $\Pra$, $\Pm$ in these variables. Integration by parts gives
\begin{equation}\label{eq:form}
\ip{Lx}x=\abs x^2+\int_A x\cdot\mathcal V x ,
\end{equation}
where $\mathcal V(\rr)$ is a symmetric $7\times7$ matrix without derivatives, zero outside the shell: the strain $\mathcal S(\bar\uu)=\frac12(\nabla\bar\uu+\nabla\bar\uu^{\!\top})$ acts on $\uu$, $-\Pm\,\mathcal S(\bar\uu)$ acts on $\bb$, the current $\curl\bar\bb$ couples $\uu$ and $\bb$, and buoyancy and the gradient of $\bar T$ couple $\uu$ and $\theta$. The Coriolis force, the advection by $\bar\uu$, the drift and all other terms cancel. So $L$ is the identity plus a compact symmetric part plus a skew part. In the present state the compact part is not small. The matrix \eqref{eq:matrix} below, without its terms with $W$ and $\kappa$, is a lower bound of the form \eqref{eq:form}; computed without control of the rounding it has \NegativeCount\ negative eigenvalues, the lowest near \LowestMode.

\paragraph{Lifting the bad directions.}
Let $W$ be a list of $N_W$ vectors $w_j$ of $H$, and $D$ a diagonal matrix with entries $D_j>0$. We write $W^{\!\top}x$ for the vector of the products $\ip{w_j}x$ and put
\[
Mx=Lx+\sum_jD_j\ip{w_j}x\,w_j .
\]

\begin{lemma}\label{lem:pi}
If $\ip{Mx}x\ge\kappa\abs x^2+(p_0-\kappa)\abs{W^{\!\top}x}^2$ for all $x$, with $0<\kappa<p_0$, then $M$ is invertible, $\abs{M^{-1}}\le1/\kappa$ and $\abs{W^{\!\top}M^{-1}}\le\pi_0=\dfrac1{2\sqrt{\kappa(p_0-\kappa)}}$.
\end{lemma}
\begin{proof}
$M$ is bounded and coercive, so it is invertible (Lax--Milgram). With $f=Mx$ we have $(p_0-\kappa)\abs{W^{\!\top}x}^2\le\abs f\abs x-\kappa\abs x^2\le\abs f^2/(4\kappa)$.
\end{proof}

\paragraph{From $M$ back to $L$.}
The rest is linear algebra of the size $N_W+1$. For each $j$ let $z_j$ be an approximate solution of $Mz_j=w_j$, and $z_g$ one of $Mz_g=g$ with $g=-(\partial_\varphi\hat x,\cdot)/n_g$; here $\hat x$ is an approximation of $\xb$ in a smaller finite space and $n_g>0$ a normalising number, which we take close to the norm of the functional. Let $r_j,r_g$ bound the norms of the residuals $w_j-Mz_j$, $g-Mz_g$ in $H$, and let
\[
B=\begin{pmatrix}1-W^{\!\top}ZD& W^{\!\top}z_g\\ \psi^{\!\top}&0\end{pmatrix},\qquad e=\Bigl(\sum_jD_j^2r_j^2+r_g^2\Bigr)^{1/2},\qquad q=\abs{B^{-1}}\,\pi_0\,e,
\]
with a unit vector $\psi\in\R^{N_W}$ that defines the phase condition $\ell(x)=\psi\cdot W^{\!\top}x$.

\begin{proposition}\label{prop:inverse}
If $q<1$, the problem $Lx+sg=f$, $\ell(x)=0$ has exactly one solution for each $f\in H$, and with $\mathfrak z=\Abs{[\,ZD,\,-z_g]\,B^{-1}}$
\[
\abs x\le\Bigl(\frac1\kappa+\frac{\pi_0\,(\mathfrak z+\abs{B^{-1}}e/\kappa)}{1-q}\Bigr)\abs f,\qquad
\abs s\le\frac{\pi_0\,\bigl(\abs{\psi_*}+\abs{B^{-1}}q\bigr)}{1-q}\,\abs f ,
\]
where $\psi_*$ is the last row of $B^{-1}$.
\end{proposition}
\begin{proof}
Put $\alpha=W^{\!\top}x$. The equation is $Mx=f+WD\alpha-sg$, so $x=M^{-1}f+M^{-1}WD\alpha-sM^{-1}g$. Its product with $W^{\!\top}$ and the phase condition give a linear system for $(\alpha,s)$ with the matrix $B_*$ that has $M^{-1}w_j$, $M^{-1}g$ in the place of $z_j,z_g$, and the right side $(W^{\!\top}M^{-1}f,0)$, of length at most $\pi_0\abs f$. By Lemma~\ref{lem:pi} $\abs{B-B_*}\le\pi_0e$. So $\abs{(B_*-B)B^{-1}}\le q<1$, the matrix $B_*=\bigl(1+(B_*-B)B^{-1}\bigr)B$ is invertible, and $(\alpha,s)=B^{-1}\bigl(1+(B_*-B)B^{-1}\bigr)^{-1}(W^{\!\top}M^{-1}f,0)$. The two bounds follow, since $\abs{M^{-1}w_j-z_j}\le r_j/\kappa$.
\end{proof}

Here $s=n_g\sigma$. So with $C_x$ and $C_s$ for the two factors of $\abs f$ the constant of Proposition~\ref{prop:closing} is $C=\bigl(C_x^2+\Sigma^2C_s^2/n_g^2\bigr)^{1/2}$. The difference between $\hat x$ and $\xb$ enters Proposition~\ref{prop:closing} as one more linear term of norm at most $\varepsilon_g=d\,\abs{\xb-\hat x}/\Sigma$. It replaces $C$ by $C/(1-C\varepsilon_g)$.

\paragraph{Coercivity of $M$: from infinitely many dimensions to one matrix.}
It remains to verify the hypothesis of Lemma~\ref{lem:pi}. For each kind of field and each spherical harmonic take the polynomials in $r$ of degree at most $48$ that satisfy the boundary conditions, and among them the eigenfunctions of the diffusion problem. They are orthogonal both in energy and in $L^2$, up to errors that are bounded. Let $V_N$ be the span of those of them, $f_i$, whose diffusion rate $\lambda_i$ is below a bound $\Lambda$. They are normalised in $H$, so $\norm{f_i}^2=1/\lambda_i$. They are not exact eigenfunctions of the diffusion problem in $H$, and this is the reason for the number $\varepsilon$ below. Let $w_j\in V_N$. Write $x=f+h$, $f\in V_N$, $h$ orthogonal to $V_N$ in $H$. Two numbers describe $h$:
\begin{equation}\label{eq:tail}
\norm h^2\le t\,\abs h^2,\qquad \Bigl(\sum_i\lambda_i\,(h,f_i)_0^2\Bigr)^{1/2}\le\varepsilon\,\abs h .
\end{equation}
We prove \eqref{eq:tail} by approximation theory for Legendre polynomials together with a finite eigenvalue problem for each $l$ (Appendix~\ref{app:tail}). Let $\Lambda_{\mathcal V}$ be an upper bound for the largest eigenvalue of $-\mathcal V(\rr)$ over the shell (Appendix~\ref{app:tail}). Then
\[
\ip{Mx}x\ \ge\ \abs f^2+\int f\cdot\mathcal Vf+\sum_jD_j\ip{w_j}f^2+(1-\Lambda_{\mathcal V}t)\abs h^2+2\int h\cdot\mathcal Vf .
\]

The last term decides how large $V_N$ must be. The obvious bound $2\sqrt t\,\abs h\norm{\mathcal Vf}$ would be ruinous, because $\mathcal V$ is large: its eigenvalues reach about $-2600$, and we use the bound $\Lambda_{\mathcal V}=\LamValue$. But most of $\mathcal Vf$ does not matter. First, the part of $\mathcal Vf$ in $V_N$ couples to $h$ only through $\varepsilon$. Second, $h$ has divergence-free components, so gradients in $\mathcal Vf$ do not couple to it at all. Let $G$ be the matrix of the products of $\mathcal Vf_i$ with an orthonormal family of gradients (for the field: gradients over all space, harmonic outside the shell). Then
\[
\Abs{2\int h\cdot\mathcal Vf}\le2\abs h\Bigl(\sqrt t\,(f^{\!\top}Rf)^{1/2}+\varepsilon\,\norm{\mathcal Vf}\Bigr),\qquad
R=(\mathcal V^2)_N-\mathcal V_N\,\mathrm{diag}(\lambda)\,\mathcal V_N-G^{\!\top}G ,
\]
where $f$ also denotes the vector of coefficients and the index $N$ the matrix in the basis. The third term takes the gradients out of $\mathcal Vf$. In the present state they are the larger part of it, and without this term a much larger $V_N$ would be needed. Completing squares, with $\beta_1,\beta_2>0$ and $\beta_1+\beta_2=1-\kappa-\Lambda_{\mathcal V}t$, we get:

\begin{proposition}\label{prop:matrix}
The hypothesis of Lemma~\ref{lem:pi} holds if the symmetric matrix
\begin{equation}\label{eq:matrix}
1+\mathcal V_N+W\bigl(D-(p_0-\kappa)\bigr)W^{\!\top}-\kappa-\frac t{\beta_1}R-\frac{\varepsilon^2}{\beta_2}(\mathcal V^2)_N
\end{equation}
is positive semidefinite.
\end{proposition}

The proposition is written for exactly orthonormal $f_i$; the certified deviations, below $10^{-11}$, are part of the allowance for errors. This is one matrix with \MatrixSize\ rows. We prove its positivity by one Cholesky factorisation of the matrix with its diagonal lowered by a bound for all errors, listed in Appendix~\ref{app:rounding}, and for the error of the factorisation \cite{Rump2006,Rump2010}. The vectors $w_j$ are approximate eigenvectors, for the lowest eigenvalues, of the same matrix without its terms with $W$ and $\kappa$, so the choice of $W$ is adapted to the infinite-dimensional problem, not only to $\mathcal V_N$. We take $D_j=1-\mu_j$, where $\mu_j$ is the approximate eigenvalue that belongs to $w_j$, and $\beta_2=0.02$. All directions with $\mu_j<\LiftLevel$ are lifted, not only the negative ones.

\section{The shell: the residual, without a cutoff in the test functions}\label{sec:residual}

The norm of a functional on $H$ is a supremum over infinitely many test functions. It can be bounded without any cutoff, one spherical harmonic at a time. A divergence-free field is written as $\curl\curl(S\,Y\er)+\curl(\tau\,Y\er)$ and similarly for $\bb$ with $(\Pi,Q)$ in place of $(S,\tau)$, and the temperature as $\theta(r)\,Y/r$, where $Y$ runs through the spherical harmonics. Since $\xb$ is a finite sum, the products in $n(\xb,\xb;y)$ reach only degrees up to twice that of $\xb$. For each harmonic and each kind of test function the residual has the form
\[
\int_{\rin}^{\rout}(\alpha y+\beta y'+\zeta y'')\,\dd r
\]
with explicit $\alpha,\beta,\zeta$. For $\tau$, $Q$ and $\theta$ we have $\zeta=0$, and the test function vanishes at both ends. With $I\alpha$ for the integral of $\alpha$ from $\rin$ this is $\int(\beta-I\alpha-c)\,y'$ for each constant $c$, so its norm is at most $\min_c\norm{\beta-I\alpha-c}_{L^2(\dd r)}$ divided by $\sqrt{l(l+1)}$ or, for $\theta$, by $1$, apart from the constant weights of \eqref{eq:norm}. For the poloidal flow $y=S$ and $S'$ vanish at the ends, and the integration can be done twice: the residual is $\int(\zeta-I\beta+I(I\alpha)-p)\,S''$ for each linear function $p$. The factor $1/\sqrt{l(l+1)}$ is the same, and $\int\abs{S''}^2\le\int\abs{-S''+l(l+1)S/r^2}^2$ for $l\ge2$; the degree $l=1$ does not occur for $S$ in our class. For the poloidal field the test function enters through $-\Pi''+l(l+1)\Pi/r^2$ alone, which is an arbitrary function in $L^2$, so the norm is an explicit integral.

These bounds are not sharp for large $l$. So we first subtract from the residual its projection on a large polynomial space, whose norm is a finite sum, and apply the bounds only to the rest. Then the infinitely many remaining test functions contribute less than \ResidualRest, before rounding errors are counted. The bound for all rounding errors, \ResidualRounding, is added; it is the larger part of $\delta$.

The same procedure bounds the residuals $r_j,r_g$ of the \ColumnCount\ columns of Section~\ref{sec:inverse}. The operator in these residuals contains the full approximate solution $\xb$. Only the right side $g$ of the last column contains $\hat x$, and the number $\varepsilon_g$ of Section~\ref{sec:inverse} accounts for the difference.

\paragraph{Arithmetic.}
The radial basis functions are finite combinations of normalised Legendre polynomials that are integrated once (for $\tau$, $Q$ and $\theta$) or twice (for $S$ and $\Pi$), so that they satisfy the conditions at the walls exactly; for $\Pi$ a linear function is added for this purpose. The coefficients are double-precision numbers, and they define the functions. The values of the integrated polynomials at the quadrature nodes, and those of the spherical harmonics, were computed in ball arithmetic with 1100 bits \cite{Johansson2017}; the combinations were formed in doubled precision with a bound for the error, and rounded. Quadrature is exact in the angles. In $r$ the integrands are polynomials divided by powers of $r$, and the error of the Gauss formula is below $10^{-20}$ times the norms of the factors. For sums and products in hardware arithmetic the classical bounds \cite{Higham2002} are applied: the programs for the residual, for the matrix \eqref{eq:matrix} and for the columns run a second time with all numbers replaced by bounds of their absolute values and all signs by plus. Appendix~\ref{app:rounding} has the details.

\section{The shell: numbers, and proof of Theorem \ref{thm:shell}}\label{sec:numbers}

\begin{table}[t]
\centering
\begin{tabular}{@{}p{0.62\textwidth}l@{}}
\toprule
Approximate solution: degree and order up to $168$, radial polynomials of degree up to $88$ & \StateUnknowns\ unknowns\\
Residual $\delta$ & \Residual\\
\midrule
Diffusion rates $\lambda_u$, $\lambda_\theta$, $\lambda_b$ (lower bounds) & \RateU, $\pi^2$, \RateB\\
Constants $\gamma$, $d$ & \GammaConst, \DriftConst\\
Bound $\Lambda$ of the diffusion rates in $V_N$; size of the matrix \eqref{eq:matrix} & \CutValue; \MatrixSize\\
Tail numbers $t$, $\varepsilon$ in \eqref{eq:tail} & \TailT, \TailEps\\
Largest eigenvalue of $-\mathcal V$ over the shell & \LamValue\\
Coercivity constants $\kappa$, $p_0$ of $M$ & \KappaValue, \PzeroValue\\
Number of lifted directions & \ModeCount\\
Largest residual of a column & \ColumnWorst\\
Norm of the inverse of the bordered matrix, $q$, $\mathfrak z$ & \BorderNorm, \QValue, \TransferValue\\
Factors $C_x$ and $C_s/n_g$; distance $\abs{\xb-\hat x}$ & \CxValue, \CsValue; \GapValue\\
Constant $C$ for $\Sigma=\WeightS$, corrected with $\varepsilon_g$ & \CValue\\
Left side of \eqref{eq:condition} & \Condition\\
Distance $\rho$ of the exact from the approximate solution & \Radius\\
Radius of the ball of Proposition~\ref{prop:closing} without a second solution & \UniqueRadius\\
\bottomrule
\end{tabular}
\caption{Certified numbers for the rotating shell. Upper bounds are rounded up, lower bounds down. Numbers that depend on others are computed from the unrounded ones.}
\label{tab:numbers}
\end{table}

Table~\ref{tab:numbers} lists the numbers. The condition \eqref{eq:condition} holds. So Proposition~\ref{prop:closing} gives an exact solution $(x,\omega)$ of \eqref{eq:weak} with $\abs{x-\xb}\le\rho$ and $\abs{\omega-\omb}\le\rho/\Sigma$, and Lemma~\ref{lem:regularity} makes it smooth. For comparison, $\abs{\xb}\approx\StateNorm$.

Each quantity in (a)--(c) is a quotient of sums of terms $Q(x)$ for which $\sqrt Q$ is a seminorm with $\sqrt{Q(x)}\le c_Q\abs x$. So $\Abs{\sqrt{Q(x)}-\sqrt{Q(\xb)}}\le c_Q\rho$. For the kinetic energy $c_Q^2=1/(2V\lambda_u)$, for the magnetic energy $c_Q^2=\Pm/(2V\lambda_b)$, and for the two losses $\int\abs{\curl\uu}^2$ and $\Pm^{-1}\int\abs{\curl\bb}^2$ it is $1$. Outside the shell the part $\bb_l$ of degree $l$ of a potential field satisfies
\[
\int_{r>\rout}\abs{\nabla\bb_l}^2=\frac{l+2}{\rout}\int_{r=\rout}\abs{\bb_l}^2=\frac{(l+2)(2l+1)}{\rout^2}\int_{r>\rout}\abs{\bb_l}^2 ,
\]
so $c_Q^2=\Pm\,\rout^2/9$ for the energy outside. Finally, \eqref{eq:weak} with $y=(\uu,0,\bb)$ says that the work of the buoyancy is the sum of the two losses. This proves (a)--(c). For part (d), let $(x',\omega')$ be a drifting solution of the class close to $(x,\omega)$. The functional $\ell$ is built from finitely many harmonics, so its value on a rotation of $x'$ is a smooth function of the angle. At the solution $x$ the derivative of this function is $\ell(\partial_\varphi x)$. It is not zero: otherwise $(\partial_\varphi x,0)$ or, if $\partial_\varphi x=0$, the pair $(0,1)$ would be in the kernel of the linearised problem at the solution, which is invertible because the map in the proof of Proposition~\ref{prop:closing} is a contraction. So a small rotation of $x'$ satisfies the phase condition, and Proposition~\ref{prop:closing} applies. \qed

\section{The layer: a dynamo below the onset of convection}\label{sec:layer}

\paragraph{Setting.}
The equations \eqref{eq:layer}, the plates, the cell and the class are those introduced before Theorem~\ref{thm:layer}. All function spaces below consist of fields of the class: $\vv$ and $\BB$ are divergence-free, the horizontal means of $\BB$ over the cell vanish, those of $\vv$ vanish because of the half turn, and the boundary conditions are part of the spaces with two derivatives.

\paragraph{Neither can exist alone at infinite Prandtl number.}
A Fourier mode of $\theta$ with horizontal wave vector $\mathbf k$ and the factor $\sin j\pi z$ has $-\Delta=K:=\abs{\mathbf k}^2+j^2\pi^2$. Without a field, steady convection sets in at $\Ra_{\mathrm c}$, with
\begin{equation}\label{eq:Rac}
\Ra_{\mathrm c}=\min\frac{K^3+\Omega^2j^2\pi^2}{\abs{\mathbf k}^2}
\end{equation}
over the modes of the cell with $\mathbf k\ne0$, $j\ge1$ \cite{Chandrasekhar1961}.

\begin{proposition}\label{prop:alone}
\begin{enumerate}
\item[(a)] Let the Prandtl number be infinite, $\eta/\kappa_T>0$, $\Omega>0$ and $0\le\Ra<\Ra_{\mathrm c}$. If $\BB=0$, every solution of \eqref{eq:layer} tends to rest exponentially, whatever its size at the start.
\item[(b)] If $\vv=0$, the field decays exponentially.
\item[(c)] If $0<\Ra<27\pi^4/4=657.5\ldots$, every solution in the class tends to rest exponentially, with or without a field, for all $\Omega$, all $\Pra$ and $\Pm$, finite or infinite, and all sizes at the start. (Where the equation for $\vv$ or $\theta$ has no time derivative, this is meant for the integral of $\norm{\nabla\vv}^2$ or $\norm{\nabla\theta}^2$ from $t$ to $\infty$.)
\end{enumerate}
Here a solution is a smooth one, or a weak one that satisfies the energy inequality from time $s$ to time $t$ for almost all $s\ge0$, among them $s=0$, and all $t>s$.
\end{proposition}
\begin{proof}
(a) At each time $\vv$ is determined by $\theta$, mode by mode: $v_z=\Ra\,\abs{\mathbf k}^2K\,(K^3+\Omega^2j^2\pi^2)^{-1}\,\theta$, and the horizontal mean of $\vv$ is zero. The factor is real. Since $\nabla\cdot\vv=0$ and $\theta=0$ at the plates, $\int\theta\,\vv\cdot\nabla\theta=0$, and
\[
\frac{\eta}{\kappa_T}\,\frac{\dd}{\dd t}\,\frac{\norm\theta^2}2=-\sum K\Bigl(1-\frac{\Ra\,\abs{\mathbf k}^2}{K^3+\Omega^2j^2\pi^2}\Bigr)\abs{\hat\theta}^2\le-\pi^2\Bigl(1-\frac{\Ra}{\Ra_{\mathrm c}}\Bigr)\norm\theta^2 .
\]
(b) Here $\partial_t\BB=\Delta\BB$, and every mode in the class has $K\ge\min(\pi^2,k^2)$, because the mean of $\BB$ is zero.
(c) Multiply the three equations by $\vv$, $\Ra\,\theta$ and $\BB$ and integrate. The Coriolis force and the advection do no work, and the work of the Lorentz force cancels against the induction term. With $\phi=\Ra^{1/2}\theta$ the sum is
\[
\frac{\dd}{\dd t}\Bigl(\frac{\norm\vv^2}{2\Pm}+\frac{\Pra\norm\phi^2}{2\Pm}+\frac{\norm\BB^2}2\Bigr)=-\norm{\nabla\vv}^2-\norm{\nabla\phi}^2-\norm{\curl\BB}^2+2\,\Ra^{1/2}\!\int\phi\,v_z .
\]
Rayleigh's inequality $2\int\phi\,v_z\le(27\pi^4/4)^{-1/2}\bigl(\norm{\nabla\vv}^2+\norm{\nabla\phi}^2\bigr)$ for stress-free plates and the inequality of Poincar\'e finish the proof; the half turn excludes a uniform flow. For infinite $\Pra$ the first term on the left is absent, and $\Pra/\Pm$ is $\eta/\kappa_T$; for infinite $\Pm$ and finite $\Pra$ the first two are absent. The term with $\BB$ is always there. So the terms that remain decay exponentially, and with them the integral of the right side from $t$ to $\infty$, which contains $\norm{\nabla\vv}^2+\norm{\nabla\phi}^2$ with a positive factor.
\end{proof}

Part (a) is an instance of a known principle: if the linear operator is symmetric, the limits of linear stability and of energy stability are the same \cite{GaldiStraughan1985}. Here the operator is symmetric because the flow follows the temperature without delay. We do not know whether (a) holds for finite $\Pra$; for small $\Pra$ convection of finite amplitude has been found below $\Ra_{\mathrm c}$ \cite{Veronis1959}. By (c) every dynamo in the class needs $\Ra\ge657.5$. Rotation raises the onset far above this number: for the values of Theorem~\ref{thm:layer}, $\Ra_{\mathrm c}$ is about $1.9$ million. So there is room between the two, and in it a field can free the flow from a part of the constraint of rotation.

\paragraph{The limit of large magnetic Prandtl number.}
Let $0<\Ra<\Ra_{\mathrm c}$. For $\Pm\to\infty$ the left sides of the first two equations in \eqref{eq:layer} contain only the Coriolis force. What remains is linear in $(\vv,\theta)$. On each mode with $\mathbf k\ne0$, $j\ge1$ its determinant is a nonzero multiple of $K^3+\Omega^2j^2\pi^2-\Ra\abs{\mathbf k}^2>0$. For $j=0$ there is neither $v_z$ nor $\theta$, and the Coriolis force is a gradient. For $\mathbf k=0$ the half turn excludes a flow, and $\theta$ satisfies $\Delta\theta=0$, so it vanishes. So there is exactly one solution $\vv=\mathbf V[\BB]$, quadratic in $\BB$. With $s=\omega t$ and the period $2\pi$ in $s$ one equation is left:
\begin{equation}\label{eq:limit}
\omega\,\partial_s\BB=\Delta\BB+\curl(\mathbf V[\BB]\times\BB).
\end{equation}
The Prandtl number has dropped out. A periodic solution $\BB\ne0$ has $\mathbf V[\BB]\ne0$, since without a flow the field would decay. We write $\mathbf V[\cdot,\cdot]$ for the symmetric bilinear form with $\mathbf V[\BB,\BB]=\mathbf V[\BB]$, and $L^2_sX$, $H^j_sX$ for periodic functions of $s$ with values in a space $X$ of functions on the cell. Let $\mathcal W=H^1_sL^2\cap L^2_sH^2$ and $\mathcal Z=H^2_sL^2\cap H^1_sH^2$.

\begin{proposition}\label{prop:finite}
Let $0<\Ra<\Ra_{\mathrm c}$, and let $(\BB_0,\omega_0)$ be a smooth solution of \eqref{eq:limit} in the class with $\BB_0\ne0$, $\omega_0\ne0$. Assume that for some trigonometric polynomial $\mathbf c$ in the class the linearised problem
\begin{equation}\label{eq:linlayer}
\begin{gathered}
\omega_0\partial_s\bb-\Delta\bb-\curl(\mathbf V[\BB_0]\times\bb)-2\curl(\mathbf V[\BB_0,\bb]\times\BB_0)+\sigma\,\partial_s\BB_0=\mathbf g,\\
\int\!\!\int\mathbf c\cdot\bb=0\quad\text{(over the cell and the period)}
\end{gathered}
\end{equation}
has exactly one solution $(\bb,\sigma)\in\mathcal W\times\R$ for each $\mathbf g\in L^2_sL^2$. Let $\Pra$ satisfy
\begin{equation}\label{eq:routh}
\Ra\,\abs{\mathbf k}^2<2(1+\Pra)K^3+\frac{2\Pra^2}{1+\Pra}\,\Omega^2j^2\pi^2\qquad\text{for all modes with }\mathbf k\ne0,\ j\ge1.
\end{equation}
Then there is $P_0$ such that for all $\Pm>P_0$ the equations \eqref{eq:layer} with the same $\Ra,\Omega,k$ have a solution in the class that is periodic in time, with $\BB=\BB_0+O(1/\Pm)$ in $\mathcal Z$, $\vv=\mathbf V[\BB_0]+O(1/\Pm)$ in $H^1_sH^2$ and frequency $\omega_0+O(1/\Pm)$, as functions of $s$. For infinite Prandtl number the same is true, without condition \eqref{eq:routh}, for all sufficiently small $\eta/\kappa_T$.
\end{proposition}

Condition \eqref{eq:routh} excludes the onset of oscillating convection. Together with $\Ra<\Ra_{\mathrm c}$ it is the criterion of Routh and Hurwitz for the linear stability of rest in the class. For the values of Theorem~\ref{thm:layer} it holds for all $\Pra\ge\frac14$ in the cell of the theorem. At $\Pra=\frac14$ the room is small: there oscillations set in at $0.9193\ldots\,\Ra_{\mathrm c}$, only two percent above our heating. In a wider layer other wave numbers are possible, and for small $\Pra$ oscillating convection starts there at much lower heating. Put $a=\abs{\mathbf k}^2/\pi^2>0$ and $R=\Ra/\pi^4$. The right sides of both criteria grow with $j$, so $j=1$ is enough, and there they have the form $R\,a<c\,(a+1)^3+e$ with constants $c,e>0$. This holds for all $a>0$ if $27\,c\,(R+e)^2>4R^3$. With exact fractions one finds that it is true for the steady onset, and for \eqref{eq:routh} if $\Pra\ge\frac58$. So for these $\Pra$ and for infinite $\Pra$ rest is linearly stable for every horizontal period. For $\Pra=\frac14$ this is not so: in a wider layer oscillations with $\abs{\mathbf k}^2\approx27\pi^2$ grow already at $0.3\,\Ra_{\mathrm c}$. (A uniform horizontal flow, which the half turn excludes, neither grows nor decays between stress-free plates.)

\begin{lemma}\label{lem:time}
Under the assumption on \eqref{eq:linlayer} the inverse is bounded, and the same problem has exactly one solution in $\mathcal Z\times\R$ for each $\mathbf g\in H^1_sL^2$, with a bounded inverse.
\end{lemma}
\begin{proof}
The map from $(\bb,\sigma)$ with $\int\!\!\int\mathbf c\cdot\bb=0$ to $\mathbf g$ is bounded and bijective between Banach spaces, so its inverse is bounded. Let $(\bb,\sigma)\in\mathcal W\times\R$ be the solution and $\bb_h$ the difference quotient of $\bb$ in $s$. Since $\BB_0$ is smooth, $\bb_h$ solves an equation \eqref{eq:linlayer} with $\sigma=0$ and with a right side that is bounded in $L^2_sL^2$ for $h\to0$, and $\int\!\!\int\mathbf c\cdot\bb_h$ is bounded. The value of this integral can be corrected by a bounded multiple of $\partial_s\BB_0$, which solves the homogeneous equation; $\int\!\!\int\mathbf c\cdot\partial_s\BB_0\ne0$ by uniqueness. So $\bb_h$ is bounded in $\mathcal W$, that is $\partial_s\bb\in\mathcal W$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:finite}]
Put $\varepsilon=1/\Pm$, $w=(\vv,\theta)$, $\mathsf M=\mathrm{diag}(1,1,1,\Pra)$; for infinite Prandtl number $\varepsilon=\eta/\kappa_T$, $\mathsf M=\mathrm{diag}(0,0,0,1)$. Let $\mathsf L$ be the linear operator on the right side of the first two equations of \eqref{eq:layer}, with the Coriolis force. They read $\varepsilon\mathsf M(\omega\partial_sw+\vv\cdot\nabla w)=\mathsf Lw+((\curl\BB)\times\BB,0)$. Let $\omega$ stay in the interval $\abs{\omega-\omega_0}\le\frac12\abs{\omega_0}$, which does not contain zero.

\emph{Step 1.} In the class the operators $(i\nu\mathsf M-\mathsf L)^{-1}$ are bounded from $L^2$ to $H^2$ and from $H^{-1}$ to $H^1$, uniformly in $\nu\in\R$. In the variables $(\vv,\Ra^{1/2}\theta)$ the real part of the form of $i\nu\mathsf M-\mathsf L$ on a mode is at least $K-\Ra^{1/2}$ times the square of the norm. So for $K\ge2\Ra^{1/2}$ the inverse is at most $2/K$. For each of the finitely many other modes the matrix is invertible for every real $\nu$: for $\mathbf k\ne0$, $j\ge1$ by \eqref{eq:routh} and $\Ra<\Ra_{\mathrm c}$, for $j=0$, where only a horizontal flow exists, and for $\mathbf k=0$, where the class contains only temperature, because the real part of the form is $K>0$. A horizontally uniform flow is not in the class. The inverse stays bounded for $\nu\to\pm\infty$. Hence $\mathsf K_\varepsilon=(\varepsilon\omega\mathsf M\partial_s-\mathsf L)^{-1}$ is bounded from $H^1_sL^2$ to $H^1_sH^2$ uniformly in $\varepsilon$, and so is its derivative in $\omega$, because $\varepsilon\mathsf M\partial_s\mathsf K_\varepsilon=\omega^{-1}(1+\mathsf L\mathsf K_\varepsilon)$ is bounded in $H^1_sL^2$.

\emph{Step 2.} Let $w_{\BB}$ be the solution for $\varepsilon=0$, with velocity $\mathbf V[\BB]$, and put $w=w_{\BB}+\zeta$. Then
\[
\zeta=-\varepsilon\,\mathsf K_\varepsilon\mathsf M\bigl(\omega\partial_sw_{\BB}+\vv\cdot\nabla w\bigr).
\]
Let $\BB\in\mathcal Z$. Then $\BB$ is bounded in $H^2$, $\partial_s\BB$ is bounded in $H^1$, and $\partial_s^2\BB\in L^2_sL^2$. So the Lorentz force is in $H^1_sL^2$: its derivative consists of $(\curl\partial_s\BB)\times\BB$ and $(\curl\BB)\times\partial_s\BB$, bounded in $L^2$. Hence $w_{\BB}\in H^1_sH^2$. The force is also the divergence of a quadratic expression in $\BB$, up to a gradient, without a boundary term because $B_z=0$ at the plates, and $\mathsf L^{-1}$ gains two derivatives. So $\partial_s^2w_{\BB}$ is in $L^2_sH^1$, and $\partial_sw_{\BB}\in H^1_sL^2$. The product $\vv\cdot\nabla w$ is in $H^1_sL^2$ for $w\in H^1_sH^2$. By Step 1 the equation for $\zeta$ is a contraction in $H^1_sH^2$ for small $\varepsilon$. Its solution is $O(\varepsilon)$ and depends on $(\BB,\omega)\in\mathcal Z\times\R$ with a Lipschitz constant $O(\varepsilon)$ on bounded sets.

\emph{Step 3.} The induction equation becomes $\omega\partial_s\BB-\Delta\BB-\curl(\mathbf V[\BB]\times\BB)=\curl(\boldsymbol\zeta_v\times\BB)$ with the velocity part $\boldsymbol\zeta_v$ of $\zeta$. The right side is $O(\varepsilon)$ in $H^1_sL^2$, also in the Lipschitz sense. The left side is a smooth map from $\mathcal Z\times\R$ to $H^1_sL^2$, and by Lemma~\ref{lem:time} its derivative at $(\BB_0,\omega_0)$ is invertible under the phase condition. The contraction principle gives the solution. It is smooth by the usual regularity of the linear problems.
\end{proof}

\paragraph{The periodic solution of the limit problem.}
\begin{proposition}\label{prop:limit}
Let $k^2=80\pi^2$, $\Omega=\frac{2025}2\pi^2$ and $\Ra=\frac9{10}\Ra_{\mathrm c}$. Equation \eqref{eq:limit} has a smooth solution $(\BB_0,\omega_0)$ in the class with $\omega_0\in[\LayerFreqLow,\LayerFreqHigh]$. The root mean square over the cell and the period lies in $[\LayerFieldLow,\LayerFieldHigh]$ for $\BB_0$ and in $[\LayerFlowLow,\LayerFlowHigh]$ for the flow $\mathbf V[\BB_0]$. The assumption of Proposition~\ref{prop:finite} on \eqref{eq:linlayer} is satisfied.
\end{proposition}

The proof takes the rest of this section. From here on lengths are in units of $1/\pi$ and times in units of $1/\pi^2$. So $\BB$, $\vv$ and $\omega$ of \eqref{eq:limit} are $\pi$, $\pi$ and $\pi^2$ times the quantities used here, and we put $\Omega'=\Omega/\pi^2=\frac{2025}2$, $\Ra'=\Ra/\pi^4$. The wave vectors are $\mathbf K=(\sqrt{80}\,m,\sqrt{80}\,n,l)$ with integers $m,n,l$, and $\mathcal D=-\Delta$ is the multiplication by the whole number $\abs{\mathbf K}^2$. In our class $m+n+l$ is odd for the field, so $\mathcal D\ge1$. With $\nu=1/\omega$ the equation is
\begin{equation}\label{eq:orbit}
\partial_s\BB=\nu\bigl(-\mathcal D\BB+\mathcal N(\BB)\bigr),\qquad\mathcal N(\BB)=\curl(\mathbf V[\BB]\times\BB).
\end{equation}
We write $\abs\cdot$ for the $L^2$ norm over the cell with volume normalised to one (for vectors and matrices it is the usual length and norm), $a\cdot b$ for the product, $\langle\cdot\rangle$ for the mean over a quarter of the period, and
\[
\norm\bb_Y=\max\bigl(\sup_s\abs{\nabla\bb},\ \langle\abs{\mathcal D\bb}^2\rangle^{1/2}\bigr).
\]

\paragraph{The approximate solution.}
$\bar\BB$ is a trigonometric polynomial with \LayerModes\ basis functions in space and the odd frequencies up to \LayerTopFrequency\ in $s$, and $\bar\nu>0$ is a number. The coefficients are double-precision numbers, and the symmetry $\bar\BB(s+\pi/2)=\mathsf Q^{\top}\bar\BB(s)$, with the quarter turn $\mathsf Q$, holds for them exactly. The residual $\boldsymbol\rho=\partial_s\bar\BB-\bar\nu(-\mathcal D\bar\BB+\mathcal N(\bar\BB))$ is a finite sum too, since $\mathcal N$ is cubic. We computed all its modes in arithmetic of twice the usual precision \cite{JoldesMullerPopescu2017}, on grids fine enough to be exact, and find $\delta:=\langle\abs{\boldsymbol\rho}^2\rangle^{1/2}\le\LayerResidual$. This contains a proved bound for the rounding errors, as all numbers of this section do; the formulas are in Appendix~\ref{app:layerrounding}.

Look for a solution $\BB=\bar\BB+\bb$, $\nu=\bar\nu(1+y)$. With $\mathcal T=-\mathcal D+\mathcal N'(\bar\BB)$ and the quadratic and cubic parts $\mathcal R_2(\bb)$, $\mathcal R_3(\bb)$ of $\mathcal N(\bar\BB+\bb)$, equation \eqref{eq:orbit} becomes
\begin{equation}\label{eq:pert}
\partial_s\bb-\bar\nu\mathcal T\bb-y\,\partial_s\bar\BB=\mathbf g,\qquad
\mathbf g=-(1+y)\boldsymbol\rho+\bar\nu(1+y)\bigl(\mathcal R_2(\bb)+\mathcal R_3(\bb)\bigr)+\bar\nu y\,\mathcal T\bb .
\end{equation}

\begin{lemma}\label{lem:products}
There are explicit constants $C_2,C_3,C_T$ such that $\langle\abs{\mathcal R_j(\bb)}^2\rangle^{1/2}\le C_j\norm\bb_Y^j$ for $j=2,3$ and $\langle\abs{\mathcal T\bb}^2\rangle^{1/2}\le C_T\norm\bb_Y$, and the same constants hold for the symmetric multilinear forms.
\end{lemma}
\begin{proof}
On a flow mode $\mathbf K$ we have $\mathbf V[\mathbf a,\bb]_{\mathbf K}=S_{\mathbf K}\Pi_{\mathbf K}(i\mathbf K\cdot\mathrm{sym}(\mathbf a\bb)_{\mathbf K})$ with the projection $\Pi_{\mathbf K}$ orthogonal to $\mathbf K$. In the plane orthogonal to $\mathbf K$, with the unit vectors along $\mathbf K\times(\mathbf K\times\ez)$ and $\ez\times\mathbf K$,
\[
S_{\mathbf K}^{-1}=\begin{pmatrix}\abs{\mathbf K}^2-\Ra'\,k_h^2/\abs{\mathbf K}^4&-\Omega'l/\abs{\mathbf K}\\ \Omega'l/\abs{\mathbf K}&\abs{\mathbf K}^2\end{pmatrix},\qquad k_h^2=80(m^2+n^2).
\]
Let $\sigma_2,\sigma_1$ be the suprema of $\abs{\mathbf K}^2\abs{S_{\mathbf K}}$ and $\abs{\mathbf K}\abs{S_{\mathbf K}}$ over the flow modes, $s_2^2=\sum\abs{S_{\mathbf K}}^2$, and $c_4^4=c_\infty^2=\sum\abs{\mathbf K}^{-4}$ over the field modes. Then $\norm\bb_{L^4}\le c_4\abs{\nabla\bb}$ (Hausdorff--Young and H\"older), $\norm\bb_\infty\le c_\infty\abs{\mathcal D\bb}$, $\abs{\nabla\mathbf V[\mathbf a,\bb]}\le\sigma_2\abs{\mathrm{sym}(\mathbf a\bb)}$, $\abs{\mathbf V[\mathbf a,\bb]}\le\sigma_1\abs{\mathrm{sym}(\mathbf a\bb)}$, and $\norm{\mathbf V[\mathbf a,\bb]}_\infty\le\frac{s_2}2\abs{\mathbf a\cdot\nabla\bb+\bb\cdot\nabla\mathbf a}$. With $\curl(\vv\times\bb)=\bb\cdot\nabla\vv-\vv\cdot\nabla\bb$ and the suprema $\beta,\beta'$ of the lengths of $\bar\BB$ and $\nabla\bar\BB$ over all points of the cell and all $s$ this gives
\[
C_2=\sigma_2c_4^2\beta+\sigma_1c_4^2\beta'+2c_\infty\sigma_2\beta+s_2(\beta+\beta'),\qquad C_3=c_\infty(\sigma_2c_4^2+s_2),
\]
and $C_T=1+\sup\abs{\bar{\mathbf V}}+\sup\abs{\nabla\bar{\mathbf V}}+2\sigma_2\beta^2+2\sigma_1\beta\beta'$ with $\bar{\mathbf V}=\mathbf V[\bar\BB]$. Here $\sigma_2\le\LayerSigmaTwo$, $\sigma_1\le\LayerSigmaOne$, $c_4^2=c_\infty\le\LayerCinf$ and $s_2\le\LayerStwo$. For $\abs m,\abs n\le24$, $\abs l\le240$ these are finite maxima and sums. For the other modes $\abs{S_{\mathbf K}}\le\abs{\mathbf K}^{-2}(1-\Ra'\abs{\mathbf K}^{-4})^{-1}$, because the work of the buoyancy is at most $\Ra'\abs{\mathbf K}^{-4}$ times that of the viscous force, and the sums are bounded by integrals. Moreover $\sup\abs{\bar{\mathbf V}}\le\LayerSupV$ and $\sup\abs{\nabla\bar{\mathbf V}}\le\LayerSupGradV$. Each product contains at most one factor $\mathcal D\bb$. We take the mean square in $s$ of this factor and the suprema of the others.
\end{proof}
The suprema over the cell and over $s$ come from values on a grid. If a real trigonometric polynomial of degree $d$ is at most $M$ in modulus at $n>2d$ equidistant points of its period, it is at most $M/\cos(\pi d/n)$ everywhere \cite{EhlichZeller1964}. We use this for one variable after the other, and for vectors and matrices in every fixed direction. The parts of $\bar\BB$ and $\bar{\mathbf V}$ with large wave numbers are bounded by the sums of the moduli of their coefficients. All values are computed as plain sums.

\begin{proposition}\label{prop:orbit}
Let $\cc_0$ be a trigonometric polynomial in the class. Assume that for each $\mathbf g\in L^2_sL^2$ the linear problem on the left of \eqref{eq:pert} with $\langle\cc_0\cdot\bb\rangle=0$ has exactly one solution, and that $\norm\bb_Y\le K_1\langle\abs{\mathbf g}^2\rangle^{1/2}$, $\abs y\le K_2\langle\abs{\mathbf g}^2\rangle^{1/2}$. Put $r=2K_1\delta$, $y_*=2K_2\delta$. If
\begin{equation}\label{eq:closing}
\begin{gathered}
(1+y_*)\bigl(\delta+\bar\nu(C_2r^2+C_3r^3)\bigr)+\bar\nu y_*C_Tr\le2\delta,\\
K_2\delta+(1+y_*)\bar\nu K_1(2C_2r+3C_3r^2)+\bar\nu K_2(C_2r^2+C_3r^3)+\bar\nu C_T(K_2r+y_*K_1)<1,
\end{gathered}
\end{equation}
then \eqref{eq:orbit} has a solution $(\bar\BB+\bb,\bar\nu(1+y))$ with $\norm\bb_Y\le r$, $\abs y\le y_*$. It is smooth, and it satisfies the assumption of Proposition~\ref{prop:finite} on \eqref{eq:linlayer}.
\end{proposition}
\begin{proof}
Let $\mathbf g\mapsto(\bb,y)$ be the solution of the linear problem, and insert it into the formula for $\mathbf g$ in \eqref{eq:pert}. By Lemma~\ref{lem:products} the first condition says that this map takes the ball $\langle\abs{\mathbf g}^2\rangle^{1/2}\le2\delta$ into itself, the second that it is a contraction there. So it has a fixed point. Since its derivative at the fixed point has norm less than one, the problem linearised at the solution is uniquely solvable too; up to factors $\nu$ and $\pi^2$ this is \eqref{eq:linlayer} with $\cc=\cc_0$. The solution is in $L^2_sH^2$ with $\partial_s\BB\in L^2_sL^2$ and in $C_sH^1$, and it is smooth by the usual regularity of parabolic equations.
\end{proof}

Here $K_2$ is much smaller than $K_1$, so the terms with $C_T$ and $y_*$ matter little, and the main part of the first condition is $4K_1^2\bar\nu C_2\delta<1$. The rest of the section proves the bounds $K_1$ and $K_2$.

\paragraph{Splitting off two directions.}
In our computations the equation $\partial_s\bb=\bar\nu\mathcal T\bb$ has one growing solution, and it has nearly the neutral one $\partial_s\bar\BB$. (This is the reason for the splitting. The proof does not use that a growing solution exists.) Let $R=(\mathbf r_u,\mathbf r_0)$ and $C=(\cc_u,\cc_0)$ be trigonometric polynomials in $s$ with finitely many modes and with the symmetry of $\bar\BB$, $R(s+\pi/2)=\mathsf Q^{\top}R(s)$ and the same for $C$, and $\Lambda=\mathrm{diag}(\lambda,0)$. Here $\mathbf r_0$ is $\partial_s\hat\BB$ with its coefficients rounded to double precision, and $\hat\BB$ is a second approximate solution with fewer modes and with frequencies up to $51$; the moduli of all coefficients of $\bar\BB-\hat\BB$ have a sum of at most $6\cdot10^{-8}$. Below only a bound of $\partial_s\bar\BB-\mathbf r_0$ is needed. We use the bound $59$ times this sum, less than $3.6\cdot10^{-6}$. In fact the moduli of the coefficients of $\partial_s\bar\BB-\mathbf r_0$, with the rounding, have a sum of at most $1.2\cdot10^{-6}$. The rate is $\lambda=\bar\nu\hat\lambda=\LayerGrowth\ldots$ with a double-precision number $\hat\lambda$ that comes from the computation of $\mathbf r_u$. All these functions come from a computation that needs no proof. We only use the exact sizes of their defects
\[
\rho_R=\partial_sR-\bar\nu\mathcal TR+R\Lambda,\qquad\rho_C=\partial_sC+\bar\nu\mathcal T^{\top}C-C\Lambda
\]
and of $C^{\top}R-1$, which is of the order $10^{-9}$. Put $N=(C^{\top}R)^{-1}$ and $P=1-RNC^{\top}$, so $PR=0$, and
\[
a=NC^{\top}\bb,\qquad w=P\bb,\qquad\bb=Ra+w,\qquad C^{\top}w=0 .
\]

\begin{lemma}\label{lem:split}
Let $\mathbf h=\mathbf g+y(\partial_s\bar\BB-\mathbf r_0)-\rho_Ra$ and $e_0=(0,1)^{\top}$. The equation \eqref{eq:pert} is equivalent to
\begin{equation}\label{eq:split}
\partial_sw=\bar\nu\mathcal Tw+P\mathbf h-RN\rho_C^{\top}w,\qquad
\partial_sa=\Lambda a+y\,e_0+NC^{\top}\mathbf h+N\rho_C^{\top}w .
\end{equation}
\end{lemma}
\begin{proof}
By definition of the defects $\partial_s(C^{\top}R)=\Lambda C^{\top}R-C^{\top}R\Lambda+\rho_C^{\top}R+C^{\top}\rho_R$, and $\partial_sN=-N\,\partial_s(C^{\top}R)\,N$. Insert this into $\partial_s(NC^{\top}\bb)$ and use $C^{\top}\bb=C^{\top}Ra$: the terms with $\Lambda C^{\top}R$ and with $\rho_C^{\top}R$ cancel. Since $NC^{\top}\mathbf r_0=e_0$ and $P\mathbf r_0=0$, the shift $y$ appears in the first equation only through $\partial_s\bar\BB-\mathbf r_0$.
\end{proof}

\paragraph{A metric for the rest.}
Let $G(s)=\mathcal D+G_1(s)$ be symmetric and a trigonometric polynomial in $s$ with $G(s+\pi/2)=\mathsf Q^{\top}G(s)\mathsf Q$, where $G_1$ acts on the \LayerInner\ basis functions with $\abs{\mathbf K}^2\le1000$ only. Let $R'$ and $C'$ be the parts of $R$ and $C$ on the modes with $\abs{\mathbf K}^2\le4300$. On $C^{\top}w=0$ the operator $\mathcal T$ is the same as $\widetilde{\mathcal T}=\mathcal T-\bar\nu^{-1}R'(\Lambda+d)C^{\top}$, $d=20\bar\nu$; this makes the two special directions decay. Suppose that for all $s$ and for all $x$ in the class
\begin{gather}
-x\cdot G'x-2\bar\nu\,x\cdot G\widetilde{\mathcal T}x\ \ge\ x\cdot\mathcal Qx,\qquad\mathcal Q=2\bar\nu(\chi G+\vartheta\mathcal D^2),\label{eq:metric}\\
\mathcal Q-\bar\nu\vartheta\mathcal D^2\ \ge\ \kappa_1^{-2}\,YY^{\top},\qquad \mathcal Q\ \ge\ \kappa_2^{-2}\,YY^{\top},\qquad Y=G(1-R'C'^{\top}),\qquad G\ \ge\ g_0\mathcal D,\label{eq:gain}
\end{gather}
with $\chi=\LayerGamma$, $\vartheta=\LayerTheta$ and constants $\kappa_1,\kappa_2>0$, $0<g_0\le1$. The equation for $w$ in \eqref{eq:split} contains $P$ in the place of $1-R'C'^{\top}$, and a term with $\rho_C$. Let $\varepsilon_1,\varepsilon_2$ be numbers with
\begin{equation}\label{eq:slip}
\abs{\bigl(P-1+R'C'^{\top}\bigr)^{\top}Gx}\le\varepsilon_1\abs{\mathcal Dx},\qquad
2\,\abs{x\cdot GRN\rho_C^{\top}x}\le\varepsilon_2\,x\cdot\mathcal Qx .
\end{equation}
They are small: $P-1+R'C'^{\top}=-R(N-1)C^{\top}-(R-R')C^{\top}-R'(C-C')^{\top}$, and since $\abs x\le\abs{\mathcal Dx}$ and $4\bar\nu(\chi\vartheta)^{1/2}(x\cdot Gx)^{1/2}\abs{\mathcal Dx}\le x\cdot\mathcal Qx$, one can take for $\varepsilon_2$ the sum of $(\mathbf r_j\cdot G\mathbf r_j)^{1/2}\,\abs{(\rho_CN^{\top})_j}/(2\bar\nu(\chi\vartheta)^{1/2})$ over the two columns.

\begin{lemma}\label{lem:energy}
Let $w$ be the solution in \eqref{eq:split}, $\varepsilon_2<1$, $H=\langle\abs{\mathbf h}^2\rangle^{1/2}$ and $\beta_0=\bar\nu\vartheta$. Then
\[
\langle\abs{\mathcal Dw}^2\rangle^{1/2}\le k_wH,\qquad k_w=\frac{\varepsilon_1+\sqrt{\varepsilon_1^2+\beta_0\kappa_1^2}}{\beta_0(1-\varepsilon_2)},
\]
\[
g_0\sup_s\abs{\nabla w}^2\le\Bigl[\frac1{2\chi\bar\nu}\Bigl(\frac{4\kappa_2^2}{(1-\varepsilon_2)^2}+\frac{4\varepsilon_1k_w}{1-\varepsilon_2}\Bigr)+\frac\pi2\Bigl(\frac{\kappa_2^2}{1-\varepsilon_2}+2\varepsilon_1k_w\Bigr)\Bigr]H^2 .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:metric} and \eqref{eq:slip} the function $E=w\cdot Gw$ satisfies
\[
\partial_sE\le-(1-\varepsilon_2)\,w\cdot\mathcal Qw+2\,(Y^{\top}w)\cdot\mathbf h+2\varepsilon_1\abs{\mathcal Dw}\abs{\mathbf h},
\]
and it has the period $\pi/2$. With the first inequality in \eqref{eq:gain},
\[
2(Y^{\top}w)\cdot\mathbf h\le(1-\varepsilon_2)\,w\cdot(\mathcal Q-\beta_0\mathcal D^2)w+\frac{\kappa_1^2}{1-\varepsilon_2}\abs{\mathbf h}^2 .
\]
The mean over the period is a quadratic inequality for $\langle\abs{\mathcal Dw}^2\rangle^{1/2}$, and $k_wH$ is its positive root. With the second inequality, $2(Y^{\top}w)\cdot\mathbf h\le2\kappa_2(w\cdot\mathcal Qw)^{1/2}\abs{\mathbf h}$. The mean gives $\langle w\cdot\mathcal Qw\rangle\le(\dots)H^2$ with the first round bracket of the lemma. Moreover $\partial_sE\le\kappa_2^2\abs{\mathbf h}^2/(1-\varepsilon_2)+2\varepsilon_1\abs{\mathcal Dw}\abs{\mathbf h}$. The supremum of $E$ is at most its mean plus the integral of this over one period. Finally $2\bar\nu\chi E\le w\cdot\mathcal Qw$ and $g_0\abs{\nabla w}^2\le E$.
\end{proof}

\paragraph{The bound $K_1$.}
Let $h_u,h_0$ be the two components of $NC^{\top}\mathbf h+N\rho_C^{\top}w$. All functions have the period $\pi/2$, and for the mean squares over it
\begin{equation}\label{eq:system}
\begin{gathered}
\abs{a_u}\le\lambda^{-1}\abs{h_u},\qquad\abs{a_0-\langle a_0\rangle}\le\tfrac14\abs{h_0},\qquad\abs y\le\abs{h_0},\qquad
\abs{\langle a_0\rangle}\le\abs{C^{\top}R-1}\,\abs a,\\
\abs{\mathbf h}\le\abs{\mathbf g}+\abs y\,\abs{\partial_s\bar\BB-\mathbf r_0}+\abs{\rho_R}\abs a,\qquad\abs{\mathcal Dw}\le k_w\abs{\mathbf h}.
\end{gathered}
\end{equation}
The first bound holds because $\abs{4ij-\lambda}\ge\lambda$ for the frequencies $4j$, the second because the lowest frequency is $4$. The mean of the equation for $a_0$ gives $y=-\langle h_0\rangle$. The phase condition and $C^{\top}\bb=C^{\top}Ra$ give $\langle(C^{\top}Ra)_0\rangle=0$. Let $z$ be the vector of the square roots of the unknown mean squares and $\gamma_0=\langle\abs{\mathbf g}^2\rangle^{1/2}$. Then \eqref{eq:system} has the form $z\le\gamma_0b+Az$ with a vector $b\ge0$ and a matrix $A\ge0$. All loops of $A$ contain a defect, so its entries along them are small. We verify $b+Av<v$ for an explicit vector $v>0$. In the order $\abs{a_u}$, $\abs{a_0-\langle a_0\rangle}$, $\abs{\langle a_0\rangle}$, $\abs y$, $\abs{\mathcal Dw}$ it is about $(\LayerVecOne,\,\LayerVecTwo,\,\LayerVecThree,\,\LayerVecFour,\,\LayerVecFive)$. Then the spectral radius of $A$ is less than one and $z\le\gamma_0(1-A)^{-1}b\le\gamma_0v$. For $\mathbf g=0$ this says $z=0$, so the solution of the linear problem is unique. For the suprema we use Lemma~\ref{lem:energy} and
\[
\sup\abs{a_u}\le\Bigl(\frac\pi{4\lambda}\Bigr)^{1/2}\frac{\langle h_u^2\rangle^{1/2}}{1-e^{-\pi\lambda/2}},\qquad
\sup\abs{a_0-\langle a_0\rangle}\le\frac\pi{4\sqrt3}\,\langle h_0^2\rangle^{1/2}.
\]
With $\bb=Ra+w$ this gives $K_1$ and $K_2$. The solution exists, because $\partial_s-\bar\nu\mathcal T$ differs from the invertible operator $\partial_s+\bar\nu\mathcal D$ by a relatively compact one: with one unknown $y$ and one condition added, the index is zero.

\paragraph{From the whole space to finitely many matrices.}
The inequalities \eqref{eq:metric} and \eqref{eq:gain} speak about infinitely many modes and all $s$. Let $F$ be the span of the \LayerBlock\ basis functions with $\abs{\mathbf K}^2\le4300$. Outside $F$ we have $G=\mathcal D$ and $Y=\mathcal D$, and \eqref{eq:gain} says $\kappa_1^{-2}\le\bar\nu\vartheta$, $\kappa_2^{-2}\le2\bar\nu\vartheta$, $g_0\le1$. For \eqref{eq:metric} write $x=x_F+x_\infty$ and $\mathcal A=\mathcal T+\mathcal D$.

\emph{Tail with tail.} The advection by $\bar{\mathbf V}$ is skew up to a commutator, which is bounded by the supremum of the norm of the symmetric part of $\nabla\bar{\mathbf V}$. The stretching is bounded by the supremum of $\abs{\nabla\bar{\mathbf V}}$, and for the part $2\curl(\mathbf V[\bar\BB,x_\infty]\times\bar\BB)$ we cut $\bar\BB$ into parts $\bar\BB_j$ with $r_{j-1}<\abs{\mathbf K}\le r_j$. In $\mathbf V[\bar\BB_j,x_\infty]$ only flow modes with $\abs{\mathbf K}\ge\sqrt{4300}-r_j$ occur. For small $r_j$ the supremum of $\abs{\mathbf K}^2\abs{S_{\mathbf K}}$ over them is close to $1$, and for large $r_j$ the supremum of $\bar\BB_j$ is tiny. This gives $\mathcal Dx_\infty\cdot\mathcal Ax_\infty\le t\,\abs{\mathcal Dx_\infty}^2$ with $t\le\LayerTail$. So the tail leaves the positive term $2\bar\nu\tau\abs{\mathcal Dx_\infty}^2$, $\tau=1-\vartheta-\chi/4300-t$.

\emph{Coupling.} The cross terms of $x_F$ and $x_\infty$ are $-2\bar\nu\,\mathcal Dx_\infty\cdot(\mathcal M_0+\mathcal M_1)x_F$ with
\[
\mathcal M_0=\Pi_\infty\bigl(\mathcal A+\mathcal D^{-1}\mathcal A^{\top}\mathcal D\bigr)\Pi_F,\qquad
\mathcal M_1=\Pi_\infty\mathcal D^{-1}\mathcal A^{\top}G_1\Pi_F ,
\]
where $\Pi_F,\Pi_\infty$ are the projections on $F$ and its complement, up to a tiny term from the part of $C$ outside $F$. Completing the square costs $\frac{\bar\nu}{2\tau}\abs{(\mathcal M_0+\mathcal M_1)x_F}^2$, and we use $\abs{a+b}^2\le\frac54\abs a^2+5\abs b^2$. Bounds with absolute values would make $\mathcal M_0$ larger than one relative to $\mathcal D$ and ruin the proof. So for the \LayerShell\ modes with $4300<\abs{\mathbf K}^2\le11000$ we compute $\mathcal M_0$ and $\mathcal M_1$ as matrices. Modes beyond $11000$ are bounded by the parts of $\bar\BB$ and $\bar{\mathbf V}$ with large wave numbers.

In $\mathcal M_0$ the two directions of the coupling partly cancel. We divide $F$ into nine shells of $\abs{\mathbf K}$ and compute, from the stored matrices, the norms of the corresponding parts of $\mathcal M_0\mathcal D^{-1}$ at $48$ equidistant points of the quarter period. The stored matrix is a trigonometric polynomial of degree $34$ in $s$, so the largest value times $1/\cos(34\pi/192)<1.18$ is a bound for all $s$. What it lacks compared with $\mathcal M_0$ is added below. If $a_i$ is the bound for the $i$-th shell and $x_i$ the part of $x_F$ in it, then $(\sum_ia_i\abs{\mathcal Dx_i})^2\le\sum_ia_i\,\sum_ia_i\abs{\mathcal Dx_i}^2$, a diagonal matrix. With the modes beyond $11000$ and everything that the matrices leave out, $\abs{\mathcal M_0x_F}\le\LayerCoupling\,\abs{\mathcal Dx_F}$.

The other part $\mathcal M_1$ is not small, but it acts only on the inner block. There we subtract the matrix $\frac{\bar\nu}{2\tau}\cdot10\,\widehat{\mathcal M}_1^{\top}\widehat{\mathcal M}_1$ with the computed matrix $\widehat{\mathcal M}_1$ of $\mathcal M_1$; the factor is $10$ and not $5$, because the difference $\mathcal M_1-\widehat{\mathcal M}_1$ is split off once more.

\emph{What the matrices leave out.} Four steps lead from $\mathcal A$ to the computed matrices. First the modes beyond a cut are left out in the flow $\mathbf V[\bar\BB,x]$. Then $\bar\BB$ is replaced by $\hat\BB$. Then the modes beyond a cut are left out in $\mathbf V[\hat\BB]$. Last, only the frequencies in $s$ up to $2J$ are kept, with $2J=34$, and $2J=52$ for the rows of the inner block. The first three steps are bounded with the suprema and the sums of the moduli as above. For the last one write $\hat\BB=\sum_h\hat\BB_he^{ihs}$ with the odd frequencies $h$ of both signs. Let $p_h$ be the sum of the moduli of the coefficients of $\hat\BB_h$, and $q_h$ the same sum with the factors $\abs{\mathbf K}$. The part of $\mathcal Ax$ that comes from $\hat\BB_h$ and $\hat\BB_{h'}$ has the frequency $h+h'$ and is at most $\bigl((3\sigma_2+\sigma_1)p_hp_{h'}+2\sigma_1p_hq_{h'}\bigr)\abs{\mathcal Dx}$. The kept harmonics come from the values at $J+1$ equidistant points of the quarter period. So a frequency with $\abs{h+h'}\ge2J+2$ is missing, and it is folded back into at most one of the kept frequencies. Together this is at most
\[
2\sum_{\abs{h+h'}\ge2J+2}\bigl((3\sigma_2+\sigma_1)p_hp_{h'}+2\sigma_1p_hq_{h'}\bigr)\,\abs{\mathcal Dx},
\]
that is $\LayerOmitted\,\abs{\mathcal Dx}$ for $J=17$ and $\LayerOmittedRows\,\abs{\mathcal Dx}$ for $J=26$. The matrices are stored in single precision, except for the inner rows. All that is missing, with the rounding of the stored numbers, is at most $0.043\,\abs{\mathcal Dx}$ on $F$ and at most $3.3\cdot10^{-4}\,\abs{\mathcal Dx}$ on the inner rows. In the form \eqref{eq:metric} it costs at most $2\bar\nu\cdot0.063\,\abs{\mathcal Dx_F}^2$ and a tiny multiple of $\abs{G_1x_F}^2$. We subtract both from the matrix on $F$ too. The matrices for \eqref{eq:gain} contain only $G$, $R$ and $C$, and nothing is left out in them.

\emph{All $s$.} What remains are three symmetric matrices on $F$, for \eqref{eq:metric} and the first two inequalities in \eqref{eq:gain}, and one on the modes with $\abs{\mathbf K}^2\le1000$ for the last one. They are trigonometric polynomials in $s$, and a shift by $\pi/2$ conjugates them with $\mathsf Q$, so a quarter of the period is enough. Let $\Phi(s)$ be one of them, multiplied from both sides by a fixed diagonal matrix. At equidistant points $s_i$ (\LayerNodes\ for the three large matrices) we prove by a Cholesky factorisation that the computed matrix $\Phi(s_i)$ is larger than a number $\mu_1$ \cite{Rump2006,Rump2010}. Between the points a function $f(s)=x\cdot\Phi(s)x$ is at least the smaller one of its two neighbouring values minus $\frac18(s_{i+1}-s_i)^2\sup\abs{f''}$, and $\sup\abs{f''}$ is bounded by the norms of the harmonics of $\Phi$. These come from the values at $120$ equidistant points of the quarter period, which resolve all frequencies below $240$. The matrix for \eqref{eq:metric} has degree $224$. The two others have degree $324$, and their harmonics from $240$ on change the bound by at most $2\cdot10^{-24}$. The number $\mu_1$ is nearly twice as large as the sum of this loss, of all rounding errors in $\Phi$, and of three small terms in the matrix for \eqref{eq:metric}: the matrices were built with a value of $\bar\nu$ that is smaller by a relative $2.6\cdot10^{-13}$; the matrices of the coupling were built with coefficients of $\hat\BB$ before their symmetry was made exact, a change of at most $4\cdot10^{-9}$ in the sum of the moduli; and on $F$ the errors of the inner rows add to those of the other rows. Together the three terms are below $1.2\cdot10^{-3}$ in the scaled matrix.

\begin{table}[t]
\centering
\begin{tabular}{@{}p{0.66\textwidth}l@{}}
\toprule
Approximate solution: basis functions in space, highest frequency & \LayerModes, \LayerTopFrequency\\
Residual $\delta$ & \LayerResidual\\
Suprema $\beta$, $\beta'$ of $\abs{\bar\BB}$ and $\abs{\nabla\bar\BB}$ (units of this part) & \LayerSupB, \LayerSupGradB\\
\midrule
Sizes of the blocks: metric, matrix, coupling & \LayerInner, \LayerBlock, \LayerShell\\
Rate $\lambda$ of the first split direction (first digits) & $\LayerGrowth\ldots$\\
Constants $\chi$, $\vartheta$ in \eqref{eq:metric}; tail number $t$ & \LayerGamma, \LayerTheta; \LayerTail\\
Constants $\kappa_1$, $\kappa_2$, $g_0$ in \eqref{eq:gain} & \LayerKappaOne, \LayerKappaTwo, \LayerMetricLow\\
Perturbations $\varepsilon_1$, $\varepsilon_2$ in \eqref{eq:slip} & \LayerEpsOne, \LayerEpsTwo\\
Bounds $K_1$, $K_2$ of the inverse; $\bar\nu$ & \LayerKone, \LayerKtwo; \LayerNu\\
Constants $C_2$, $C_3$, $C_T$ & \LayerCtwo, \LayerCthree, \LayerCT\\
\midrule
Main part $4K_1^2\bar\nu C_2\delta$ & \LayerCondition\\
First line of \eqref{eq:closing}: left side divided by $2\delta$ (at most $1$) & \LayerCloseOne\\
Second line of \eqref{eq:closing}: left side (below $1$) & \LayerCloseTwo\\
Distance $r$ of the exact from the approximate solution & \LayerDistance\\
\bottomrule
\end{tabular}
\caption{Certified numbers for the layer. Upper bounds are rounded up. Each number was computed from the full records and not from the rounded values of the others.}
\label{tab:layer}
\end{table}

\paragraph{Proof of Proposition \ref{prop:limit} and of Theorem \ref{thm:layer}.}
Table~\ref{tab:layer} lists the numbers. Both conditions of Proposition~\ref{prop:orbit} hold. This gives the solution, with $\abs{\BB-\bar\BB}\le r$ for all $s$ and $\abs{\omega/\bar\omega-1}\le2y_*$, since $y_*<\frac12$. Moreover $\abs{\mathbf V[\BB]-\mathbf V[\bar\BB]}\le2\sigma_1\beta r+\sigma_1c_4^2r^2$. After multiplication by $\pi$ and $\pi^2$ the bounds for the frequency, the field and the flow in Proposition~\ref{prop:limit} follow. They exclude zero, so neither the field nor the flow vanishes, and part (a) is proved. Proposition~\ref{prop:finite} gives the solutions in (b) and the first part of (c); the condition \eqref{eq:routh} and the stability of rest were discussed after it. The second part of (c) is Proposition~\ref{prop:alone}. \qed

For all these solutions the heating is the only source of energy. Multiply the first equation in \eqref{eq:layer} by $\vv$ and the third by $\BB$ and integrate over the cell and one period. The time derivatives, the pressure, the Coriolis force and the advection give nothing, and the work of the Lorentz force cancels against the induction term. What remains is
\[
\Ra\int\!\!\int\theta\,v_z=\int\!\!\int\bigl(\abs{\nabla\vv}^2+\abs{\curl\BB}^2\bigr):
\]
the work of the buoyancy is the sum of the losses by viscosity and by electrical resistance.

In our computations the solution has exactly one growing direction in the class, with the rate $\lambda$ per unit of $s$. This is found by computation and not proved. If it is so, a small disturbance will in general lead away from the solution, either to rest or, possibly, to another state with a field. We make no statement about this. Dynamos below the onset of convection were found before in computations \cite{StellmachHansen2004,CooperBushbyGuervilly2020}.

\section{Discussion}\label{sec:discussion}

\paragraph{What the shell solution shows.}
At the parameters of the benchmark, a rotating shell of fluid that is heated at its inner wall has a state in which it is a magnet, and this solution exists for all times. A dipole along the axis holds about \DipoleOutside\ of the magnetic energy outside. The energy balance is part of the theorem: more than half of the heat engine's work goes into the electrical currents that carry the field.

\paragraph{Open questions.}
(1) Stability. The solution of Theorem~\ref{thm:shell} is stable in computations. The linearised operator is known here with an explicit bound of its inverse, but only for disturbances with the symmetries of the solution. A proof of stability, up to rotation about the axis, needs bounds for all disturbances and for a half plane of spectral parameters, or a quadratic form that decreases along all small disturbances. (2) Growth from a seed. In computations weak seeds die at the parameters of the benchmark \cite{Skene2025}. So a theorem that leads from a weak seed to a dipole in a shell will probably need other parameters. (3) The route to planets. The number of modes grows as $\Ek$ falls. The method needs a numerical solution of the same type with an invertible linearisation, a residual small enough for \eqref{eq:condition}, and a matrix \eqref{eq:matrix} that can still be factorised.

\appendix
\section{Tail numbers}\label{app:tail}

\paragraph{Radial problems.}
Different kinds of fields, degrees $l$ and orders $m$ are orthogonal both in energy and in $L^2$, and $m$ does not enter. So \eqref{eq:tail} splits into problems on the interval $[a,b]=[\rin,\rout]$ of length $1$. Put $\lambda=l(l+1)$,
\[
zf=-f''+\frac{\lambda}{r^2}f,\qquad \mathcal A(f)=\int_a^b\Bigl(f'^2+\frac{\lambda}{r^2}f^2\Bigr)\dd r .
\]
The functions of $r$ are those of Section~\ref{sec:residual}, and for the temperature $f$ is defined by $\theta=f(r)Y/r$. After division by the diffusivities, and by the common factor $\lambda$ except for $\theta$, the energy and the squared $L^2$ norm are
\[
\begin{array}{lll}
\tau,\ Q,\ \theta: & \mathcal A(f)\ \text{ and }\int f^2, & f(a)=f(b)=0;\\[2pt]
S: & \int(zf)^2\ \text{ and }\mathcal A(f), & f=f'=0\ \text{at both ends};\\[2pt]
\Pi: & \int(zf)^2\ \text{ and }\mathcal A(f)+\tfrac lb f(b)^2+\tfrac{l+1}a f(a)^2, & f'(a)=\tfrac{l+1}a f(a),\ f'(b)=-\tfrac lb f(b).
\end{array}
\]
In the last line the two end terms are the squared $L^2$ norms of the field in the exterior and in the core. We write $\mathcal E(f)$ for the energy, $\mathcal M(f)$ for the squared $L^2$ norm, and $\mathcal A_*$ for $\mathcal A$ with the end terms in the case of $\Pi$ and $\mathcal A_*=\mathcal A$ otherwise. Then $\mathcal A_*(f)=\int f\,zf$ in all cases. Let $\nu>0$ be a lower bound of $\mathcal A_*(f)/\int f^2$: here $\nu=\lambda/b^2+\pi^2$, and for $\Pi$ it is $\lambda/b^2+k^2$ with the first positive root $k$ of $(k^2-\alpha\beta)\sin k=k(\alpha+\beta)\cos k$, $\alpha=(l+1)/a$, $\beta=l/b$.

\begin{lemma}\label{lem:tail}
Let $n\ge1$ for $\tau$, $Q$, $\theta$ and $n\ge3$ for $S$, $\Pi$. Let $y$ be orthogonal in energy to all polynomials of degree at most $n$ that satisfy the boundary conditions of its kind, and put $\delta_j=\tfrac12\bigl((j+1)(j+2)\bigr)^{-1/2}$. Then $\mathcal M(y)\le c^2\,\mathcal E(y)$, where for $\tau$, $Q$, $\theta$
\[
c=T\,\delta_{n-1}\Bigl(1+\frac\lambda{a^2}\delta_{n-1}^2\Bigr)^{1/2},\qquad T=\tfrac12\Bigl(1+\sqrt{1+3\lambda/(\lambda-\tfrac34)^2}\Bigr)\quad(T=1\text{ for }l=0),
\]
and for $S$, $\Pi$
\[
c=\delta_{n-2}\,(1+\delta_{n-3}K)\Bigl(1+\frac\lambda{a^2}\delta_{n-2}\delta_{n-3}\Bigr),\qquad
K=\frac1{\sqrt\nu}\Bigl(\frac{\lambda T}{a^2}+\frac{4\lambda}{a^3\sqrt\nu}+\frac{6X}{a^2}+\frac{\lambda}{a^2}\,[S]\Bigr).
\]
The last term is present for $S$ only. For $S$, $T$ is as above and $X=\lambda/(\lambda-\frac34)$. For $\Pi$ and $l\ge2$, $T=\frac12\bigl(1+\sqrt{1+12\lambda/(\lambda-3)^2}\bigr)$ and $X=\lambda/(\lambda-3)$; for $l=1$, $X=\lambda/(a^2\nu)$ and $T=1+X$.
\end{lemma}
\begin{proof}
Let $P_j$ be the $L^2$ projection on the polynomials of degree at most $j$. Legendre's differential equation gives $\norm{f-P_jf}\le\delta_j\norm{f'}$ on an interval of length $1$, and so $\norm{f-P_jf}\le\delta_j\delta_{j-1}\norm{f''}$. By duality, a function $e$ that vanishes at both ends and for which $e'$ is orthogonal to the polynomials of degree $j$ satisfies $\norm e\le\delta_j\norm{e'}$. If $e,e'$ vanish at both ends and $e''$ is orthogonal to these polynomials, then $\norm e\le\delta_j\delta_{j-1}\norm{e''}$.

\emph{Second order.} Let $zu=y$, $u(a)=u(b)=0$, and $q'=P_{n-1}u'$, $q(a)=0$. Since $u'$ has mean zero, $q(b)=0$. So $\int y^2=\int y\,zu$ is the energy product of $y$ with $u$, hence with $e=u-q$, and $\int y^2\le\mathcal E(y)^{1/2}\mathcal E(e)^{1/2}$. Here $\norm{e'}\le\delta_{n-1}\norm{u''}$ and $\norm e\le\delta_{n-1}\norm{e'}$. Finally $\norm{u''}\le T\norm y$: test the equation $zu=y$ with $-u''$ and with $u/r^2$, and use Hardy's inequality $\int u'^2/r^2\ge\frac94\int u^2/r^4$.

\emph{Fourth order.} There is $\chi$ with the boundary conditions of the kind such that $z\chi=y-h$, where $h=0$ for $\Pi$, and for $S$ $h$ is the projection of $y$ on the span of $r^{l+1}$ and $r^{-l}$, to which $zv$ is orthogonal for every clamped $v$. So $\mathcal M(y)=\int y\,zy=\int zy\,z\chi=\int zy\,z(\chi-q)$ for each admissible polynomial $q$. Take $q''=P_{n-2}\chi''$. Then $e=\chi-q$ and $e'$ can be taken to vanish at both ends, because $e''$ is orthogonal to $1$ and $r$; so $q$ is admissible, and $\norm{ze}\le\norm{e''}(1+\lambda a^{-2}\delta_{n-2}\delta_{n-3})$. It remains to bound $e''=(1-P_{n-2})\bigl(\lambda\chi/r^2-y+h\bigr)$. The part with $y$ is at most $\delta_{n-2}\norm{y'}\le\delta_{n-2}\mathcal M(y)^{1/2}$. The two others are at most $\delta_{n-2}\delta_{n-3}$ times the norm of the second derivative, where $h''=\lambda h/r^2$ and $(\chi/r^2)''=\chi''/r^2-4\chi'/r^3+6\chi/r^4$. With $\norm{\chi''}\le T\norm y$, $\norm{\chi'}\le\nu^{-1/2}\norm y$, $\lambda\norm{\chi/r^2}\le X\norm y$ and $\norm y\le\nu^{-1/2}\mathcal M(y)^{1/2}$ this gives $K$. For $S$ the bounds with $T$ and $X$ follow as before. For $\Pi$ the function $\chi$ does not vanish at the walls, and instead of Hardy's inequality we use $-\int\chi\chi''/r^2\ge-3\int\chi^2/r^4$; the end terms in this integration by parts are $(l-1)\chi(b)^2/b^3+(l+2)\chi(a)^2/a^3\ge0$. For $\Pi$ and $l=1$ the bounds follow from $\norm\chi\le\nu^{-1}\norm y$ and the equation.
\end{proof}

\paragraph{The number $t$.}
Let $f_1,\dots,f_k$ be the basis functions of one kind and degree that belong to $V_N$, polynomials of degree at most $48$. Let $y$ be orthogonal to them in energy. Split $y=y_1+y_2$ with $y_1$ a polynomial of degree at most $n=400$ and $y_2$ orthogonal in energy to all of these. Then $\mathcal M(y_2)\le c^2\mathcal E(y_2)$ by Lemma~\ref{lem:tail}. On the polynomials the inequality $\mathcal M(y_1)\le\mu\,\mathcal E(y_1)$ for all $y_1$ orthogonal to $f_1,\dots,f_k$ follows if the matrix $\mu\mathsf E-\mathsf M+s\sum_i g_ig_i^{\!\top}$ is positive definite for some $s>0$; here $\mathsf E,\mathsf M$ are the matrices of $\mathcal E,\mathcal M$ and $g_i$ is the vector of energy products with $f_i$. This is one Cholesky factorisation of size about $400$. By the Cauchy--Schwarz inequality $\mathcal M(y)\le(\mu+c^2)\,\mathcal E(y)$. We did this for the five kinds and all $l\le110$, that is for $551$ matrices, and $t$ is the largest $\mu+c^2$. For $l>110$ all rates are at least $\lambda/b^2\ge5252>\Lambda$, so no function belongs to $V_N$, and $\mathcal M\le(b^2/\lambda)\,\mathcal E\le1.91\cdot10^{-4}\,\mathcal E$ is enough. The result is $t=\TailT$, close to $1/\Lambda=1/\CutValue$. The entries of all matrices were computed with $431$ Gauss nodes and with tables from ball arithmetic, each with a bound for its error; for the powers of $1/r$ see the next paragraph. The root $k$ in $\nu$ is computed up to $2\cdot10^{-12}$, and $\nu$ is lowered by the relative amount $10^{-11}$. The factorisations were done with the diagonal lowered by the sum of these bounds and of the rounding errors of the factorisation \cite{Rump2010}, in a basis that is almost orthonormal in energy.

\paragraph{Quadrature.}
Let $E_m(g)$ be the distance, in the maximum norm on $[a,b]$, of a continuous function $g$ to the polynomials of degree $m$.
\begin{lemma}\label{lem:quadrature}
Let $p_1,p_2$ be polynomials with $2\deg p_i\le2N-1$ and $m=2N-1-\deg(p_1p_2)\ge0$. Then the Gauss formula with $N$ nodes gives $\int_a^bp_1p_2\,g\,\dd r$ with an error of at most $2E_m(g)\norm{p_1}\norm{p_2}$. For $g=r^{-k}$ one has $E_m(g)\le2M_\rho\,\rho^{-m}/(\rho-1)$, where $M_\rho$ is the maximum of $\abs{r}^{-k}$ on the ellipse of Bernstein with the parameter $\rho$, $1<\rho<3.897$.
\end{lemma}
\begin{proof}
Let $h$ be the best approximation of $g$. The formula is exact for $p_1p_2h$. Both the integral and the sum of $p_1p_2(g-h)$ are at most $E_m(g)\norm{p_1}\norm{p_2}$ by the Cauchy--Schwarz inequality, because the formula is exact for $p_1^2$ and $p_2^2$ and its weights are positive. The second statement is Bernstein's bound for the Chebyshev coefficients of an analytic function.
\end{proof}
In this appendix $N=431$, with one exception: for the Gram matrices of the functions $f_i$ alone, which Appendix~\ref{app:rounding} needs, $N=79$ is enough, because their degree is at most $48$, again with $m\ge57$ below. The matrices and the residuals below contain products of polynomials of total degree at most $804$ with $r^{-2}$ or $r^{-4}$, so $m\ge57$ and $E_m\le10^{-27}$. For $S$ the residual is taken up to a combination of $(r/b)^{l+1}$, a polynomial, and $(a/r)^l$ with $l\le110$; then $m\ge348$ in the mixed terms and $E_m\le10^{-100}$. So the remainder is an absolute one, below $10^{-26}$ times the norms of the two factors, and far smaller than the amounts by which the rounding errors are allowed for. In the norm of a residual $f_i-zq$ below it is even a relative one: $p=r^2(f_i-zq)$ is a polynomial of degree at most $400$ with $\norm p\le b^2\norm{f_i-zq}$, so with $g=r^{-4}$ and $m=61$ the sum over the nodes is $\norm{f_i-zq}^2$ up to a factor between $1-10^{-28}$ and $1+10^{-28}$. For $S$ replace $(a/r)^l$ by a polynomial of degree $398$ first.

\paragraph{The number $\varepsilon$.}
If the $f_i$ were exact eigenfunctions, functions orthogonal to them in energy would be orthogonal in $L^2$ as well. They are eigenfunctions among the polynomials of degree $48$ only. Take any polynomial $q=\sum_j\alpha_jf_j+p$ with the boundary conditions. For $y$ orthogonal to the $f_j$ in energy, the $L^2$ product of $y$ with $f_i$ is the energy product of $y$ with $p$, plus the product of the residual $f_i-zq$ with $y$ (for $\tau,Q,\theta$) or with $zy$ (for $S,\Pi$). So it is at most $\mathcal E(y)^{1/2}\bigl(\mathcal E(p)^{1/2}+\nu^{-1/2}\norm{f_i-zq}\bigr)$, without the factor $\nu^{-1/2}$ for $S,\Pi$. For $S$ the residual counts only up to a combination of $r^{l+1}$ and $r^{-l}$. Take $q$ of degree $400$ close to the solution of $zq=f_i$. Functions with different kinds, degrees or orders do not couple, so $\varepsilon^2$ is the largest one of the sums in \eqref{eq:tail} over the $f_i$ of one kind, degree and order, with $\mathcal E(f_i)=1$. The result is $\varepsilon=\TailEps$, with rounding errors included.

\paragraph{The largest eigenvalue of $-\mathcal V$.}
Let $\mathcal V_1$ be the part of $\mathcal V$ that comes from the degrees $l\le72$ of $\xb$, written in the frame $(\er,\mathbf e_\vartheta,\mathbf e_\varphi)$. For a fixed unit vector $v\in\R^7$ the function $g=-v\cdot\mathcal V_1v$ is a trigonometric polynomial of degree $18$ in $4\varphi$. It is one of degree $72$ in $\vartheta$ if it is continued over the poles; the continued matrix at $(-\vartheta,\varphi)$ is $\mathcal V_1(\vartheta,\varphi+\pi)$ with changed signs of $\mathbf e_\vartheta$ and $\mathbf e_\varphi$, so it has the same eigenvalues. Put $r=\frac12(a+b)+\frac12\cos s$. The entries of $r^3\mathcal V_1$ are polynomials of degree at most $91$ in $r$, and the Chebyshev coefficients of $r^{-3}$ fall like $3.89^{-n}$. So $g$ is a polynomial of degree $115$ in $\cos s$ up to a remainder of relative size below $10^{-9}$. This is less than $10^{-5}$ in the result, far below the difference between the value $2731.94$ that we obtain and the value \LamValue\ that we use. By Bernstein's inequality $\abs{\partial^2g}\le j^2\sup\abs{\mathcal V_1}$ in each of the three directions, with the degree $j$ in this direction. So linear interpolation over a step $\eta$ changes $g$ by at most $\frac18\eta^2j^2\sup\abs{\mathcal V_1}$. Let $\varsigma$ be the sum of the three factors $\frac18\eta^2j^2$ in a cell of a grid. In this cell the largest eigenvalue of $-\mathcal V_1$ is at most the largest one at the corners plus $\varsigma\sup\abs{\mathcal V_1}$, and
\[
\sup\abs{\mathcal V_1}\le\frac{\max_{\mathrm{grid}}\abs{\mathcal V_1}}{1-\max\varsigma}.
\]
The grid has $379$ points in $4\varphi\in[0,2\pi)$, $378$ in $\vartheta\in(0,\pi/2)$ and $1212$ in $s\in(0,\pi)$. The reflections at the ends of the last two intervals close the gaps there, and $\max\varsigma<0.064$. The degrees above $72$ are small. For them we use that $\sum_m\abs{\mathbf Y_{lm}}^2$ is constant on the sphere for each family of scalar, vector or tensor harmonics, so that $\Abs{\sum_ma_m(r)\mathbf Y_{lm}}\le\sqrt{(2l+1)/4\pi}\,\norm{\mathbf Y_l}\,\abs{a(r)}$; the suprema over $r$ of the lengths $\abs{a(r)}$ are bounded by interpolation in $s$ as before. This gives $\sup\abs{\mathcal V-\mathcal V_1}<15$, which is added too. The tables of the radial functions come from ball arithmetic, the sums are done in double precision. Their rounding errors are bounded as in Appendix~\ref{app:rounding}. The chain of sums over the radial functions, the degrees and the orders behind one entry of $\mathcal V_1$ has fewer than $300$ steps, which gives a factor below $4\cdot10^{-14}$, and the same chain with absolute values is at most $10^6$ in the Frobenius norm at every grid point. So the error of $\mathcal V_1$ is below $4\cdot10^{-8}$. The bound for the degrees above $72$ is itself a sum of absolute values. All rounding errors together are below $10^{-5}$, and the program adds $2.3\cdot10^{-5}$. At the grid points a library routine only proposes the eigenvalues. For each radius and each $\vartheta$ let $\mu_+$ be the largest proposed eigenvalue of $-\mathcal V_1$ over $\varphi$ and $\mu_0$ the largest modulus of a proposed eigenvalue, both raised by $10^{-6}$. We prove by Cholesky factorisations \cite{Rump2006} that $\mu_++\mathcal V_1$ and $\mu_0-\mathcal V_1$ are positive definite at all these points, with an error of less than $10^{-9}$. The result is $\Lambda_{\mathcal V}\le2731.94$, and we use \LamValue. The largest bound belongs to the cells at the outer wall.

\section{Quadrature and rounding in the shell part}\label{app:rounding}

\paragraph{Integrals in $r$.}
In all radial integrals of the shell part the integrand has the form $p(r)\,r^{-k}$ with a polynomial $p$ and $k\le12$. Let $E_m(r^{-k})$ be the distance of $r^{-k}$ to the polynomials of degree $m$ in the maximum norm on $[\rin,\rout]$. Lemma~\ref{lem:quadrature} with $\rho=3.5$ gives $E_{75}(r^{-k})\le10^{-28}$. Replace $r^{-k}$ by its best approximation of degree $75$. Then all integrands are polynomials. The integrands $p$ have degree at most $272$ for the entries of the matrix \eqref{eq:matrix}, computed with $179$ nodes, and at most $354$ and $274$ for the residual and for the columns, computed with $256$ and $214$ nodes. The Gauss formula with $N$ nodes is exact up to degree $2N-1$, so it is exact in all three cases with $75$ degrees added, and by Lemma~\ref{lem:quadrature} the replacement changes integral and sum by at most $10^{-28}$ times the $L^2$ norms of the two factors. This error is an absolute one: it does not get smaller when the integral itself is small, but it is far below the rounding errors, which are also counted in this way.

\paragraph{Primitives in $r$.}
The bound for the residual contains primitives of functions $p(r)\,r^{-k}$. The program integrates the polynomial of degree $N-1$ that agrees with the function at the $N$ Gauss nodes. For polynomials of degree below $N$ this is exact. For the rest of $r^{-k}$ we need the Lebesgue constant of the nodes. Let $e_j$ be the fundamental polynomials and $h_j$ the weights on $[-1,1]$. The functions $e_j/\sqrt{h_j}$ are an orthonormal basis of the polynomials of degree below $N$, so
\[
\Bigl(\sum_j\abs{e_j(x)}\Bigr)^2\le\sum_jh_j\,\sum_j\frac{e_j(x)^2}{h_j}=2\sum_{n<N}\bigl(n+\tfrac12\bigr)P_n(x)^2\le N^2 .
\]
So the interpolation error is at most $(1+N)\,E_{75}(r^{-k})\max\abs p$ if $\deg p+75<N$, and $\max\abs p\le(\deg p+1)\norm p_{L^2(\dd r)}$. The degrees and numbers of nodes are $\deg p\le177$, $N=256$ for the residual and $\deg p\le137$, $N=214$ for the columns. The error is below $10^{-22}\norm p$. After the replacement all functions whose norms are taken have degree below $N$, so that the sums over the nodes give their norms exactly.

\paragraph{Sums and products.}
A sum of $n$ products of floating-point numbers, in any order, has an error of at most $nu/(1-nu)$ times the sum of the absolute values, where $u$ is the unit roundoff \cite{Higham2002}. Suppose that a result comes from a chain of such sums with $n_1,n_2,\ldots$ terms, whose fixed factors have relative errors of at most $4u$. Then its error is at most
\[
\Bigl(\exp\Bigl(\sum_i(n_i+8)\,u\Bigr)-1\Bigr)\cdot(\text{the same chain with absolute values and plus signs}).
\]
We compute the second factor by running the program with bounds for the absolute values of all tables and coefficients. The residual $\delta$ is computed with $u=2^{-64}$, everything else with $u=2^{-53}$. The tables are formed in doubled precision with error-free sums and products \cite{OgitaRumpOishi2005} from values in ball arithmetic. All radii of these balls are below $2^{-150}$; this was checked for every entry of every table. An entry of a table for the radial functions is a sum of $n\le130$ products. In doubled precision its error is at most $(n+8)^2\,2^{-103}$ times the sum $s$ of the absolute values. As the bound for the absolute value of the entry we take the computed one plus $10^{-6}s$, for the other tables plus $10^{-24}$. Since $138^2\cdot2^{-103}<10^{-2}\cdot10^{-6}\cdot2^{-62}$ and $2^{-150}<10^{-2}\cdot10^{-24}\cdot2^{-62}$, the errors of all entries are below $2^{-62}$, that is four units $u=2^{-64}$, times these bounds, also where the entry itself is close to zero. In the residual every table, node, weight and physical constant is stored with $64$ binary digits, products of two of them are formed with $u=2^{-64}$ or in doubled precision, and the only numbers of a shorter format are the coefficients of $\xb$ and the drift, which are exact, and the coefficients of the projection of Section~\ref{sec:residual}, which may be any numbers. As a test of the program we compared all intermediate arrays at small size with a computation with $113$-bit numbers: they agree up to $2^{-62}$ times their bounds.

\paragraph{The matrix \eqref{eq:matrix}.}
Write $\hat\lambda=\mathrm{diag}(\lambda)$, $\lambda_{\max}=\CutValue$, $N_V=\MatrixSize$ for the size of the matrix, $\norm\cdot_F$ for the Frobenius norm, $c=t/\beta_1$ and $v^2=\operatorname{tr}(\mathcal V^2)_N$. Let $s_1$, $s_2$ be the largest row sums of the error bounds of $\mathcal V_N$ and $(\mathcal V^2)_N$, and $g^2$ the product of the largest row sum and the largest column sum of the error bound of $G$. These bound the spectral norms of the errors of the three matrices. The families of functions and gradients are orthonormal up to less than $10^{-11}$ in the spectral norm. This is certified, with rounding included: all products, also the values at the walls, are bounded from the sums of the absolute values of their factors. We use $\delta_0=10^{-9}$ in its place. The error of the matrix is at most the sum of the following numbers.
\begin{itemize}
\item From $\mathcal V_N$: $s_1$. From $(\mathcal V^2)_N$: $(c+\varepsilon^2/\beta_2)\,s_2$.
\item From $\mathcal V_N\hat\lambda\mathcal V_N$: $c\,(2\lambda_{\max}^{1/2}s_1\norm{\hat\lambda^{1/2}\mathcal V_N}_F+\lambda_{\max}s_1^2)$.
\item From $G^{\!\top}G$: $c\,(2g\norm G_F+g^2)$ with $\norm G_F^2\le(1+\delta_0)v^2$. The entries of $G$ are stored in single precision, which adds $2.1\cdot2^{-24}\,cv^2$.
\item From the products of the stored matrices: $4N_Vu\,\bigl(cv^2+c\norm{\hat\lambda^{1/2}\mathcal V_N}_F^2+\norm{\mathcal V_N}_F\bigr)$ (the longest sums, those over the $94\,386$ rows of $G$, are shorter than $4N_V$), and from $W$: $100N_Vu\,N_W\max_jD_j$.
\item From the deviations from orthonormality: $10\,\delta_0(cv^2+1)$. For let the columns of $U$ be the functions $\lambda_i^{1/2}f_i$ and the gradients. If $\norm{U^{\!\top}U-1}\le\delta_0$, the orthogonal projection on their span is $U(U^{\!\top}U)^{-1}U^{\!\top}\ge(1+\delta_0)^{-1}UU^{\!\top}$. So taking away $UU^{\!\top}$ instead of the projection changes $R$ by at most $\delta_0(\mathcal V^2)_N$. The functions $\lambda_i^{1/2}f_i$ and the gradients are exactly orthogonal to each other. The deviations also enter $\abs f^2$ and the products $\ip{w_j}f$; since they are below $10^{-11}$ and $D_j<10$, this is covered by the same item.
\end{itemize}
The sum is \AllowSum. The factorisation of the matrix lowered by this number and by $3(N_V+2)u$ times its trace, a bound for the error of the factorisation itself \cite{Rump2006,Rump2010}, ends without a negative pivot. Together with $\kappa$ the diagonal of the matrix is lowered by more than $0.1002$.

\paragraph{The columns.}
The bound for the residual $r_j$ of a column has two more terms than the one for $\delta$. The vector $w_j-z_j-WDW^{\!\top}z_j$ is itself computed, with the error of its sums. And the products $W^{\!\top}z_j$ use that the basis is orthonormal in $H$; for its deviation we add $10^{-9}\abs D\,\abs{z_j}$, where $\abs D$ is the length of the vector of the $D_j$. For $z_g$ the rounding of the drift term is added too. All these terms are below $10^{-7}$. The polynomial spaces on which the residuals are projected have bases with a Gram matrix that is $1$ up to $10^{-9}$ in the spectral norm (certified). For this deviation, and for the rounding in the sum of at most $1.7\cdot10^7$ squares, the norms of the projections are raised by the factor $(1+10^{-9})^2$, here and for $\delta$. The distance $\abs{\xb-\hat x}$ is a finite sum of squares over the nodes. By the Cauchy--Schwarz inequality, with at most $88$ orthonormal functions of $r$ for each harmonic, the rounding errors in it are below $10^{-12}\abs\xb$; we add $10^{-11}\abs\xb$.

\paragraph{The small matrices.}
Proposition~\ref{prop:inverse} needs upper bounds for $\abs{B^{-1}}$ and $\mathfrak z$. Let $X$ be the inverse of $B$ as computed. Then $B^{-1}=X(BX)^{-1}$, so
\[
\abs{B^{-1}}\le\frac{\abs X}{1-\abs{BX-1}},\qquad \mathfrak z\le\frac{\Abs{[\,ZD,\,-z_g]\,X}}{1-\abs{BX-1}} .
\]
The products $W^{\!\top}Z$, $W^{\!\top}z_g$ are sums over the $n=298\,247$ coefficients of the space of the columns, whose basis is orthonormal in $H$ up to less than $10^{-10}$. By the bound for sums above, the errors of these products and the deviation of the basis are together below $10^{-9}\norm{ZD}_F$, since $\norm W_F<14$. We allow $10^{-13}\,n$ times the largest Frobenius norm of the matrices that occur, which is more than ten times larger. The defect $\abs{BX-1}$ is at most its computed Frobenius norm plus $1.01\cdot195\,u\,\bigl\lVert\abs B\,\abs X\bigr\rVert_F$, where $\abs B$, $\abs X$ here denote the matrices of the absolute values. For the spectral norm of a matrix $Y$ with $192$ columns a library routine proposes a number $\eta$, which is raised by the factor $1+10^{-9}$. A Cholesky factorisation proves that $\eta^2-Y^{\!\top}Y$ is positive definite, with allowances for the rounding errors in the product and in the factorisation \cite{Rump2006}. So $\abs Y\le\eta$.

\paragraph{The numbers outside the shell.}
The values of the radial functions at $r=\rout$ are computed in ball arithmetic. The amplitudes of the harmonics are sums of products of these values with the coefficients, and their errors are bounded as above by the sums of the absolute values.

\section{Rounding in the layer part}\label{app:layerrounding}

Here $u=2^{-53}$, and lengths, times and norms are those of the proof of Proposition~\ref{prop:limit}; $\norm\cdot_F$ is the Frobenius norm. As in Appendix~\ref{app:rounding}, a sum of $n$ products, in any order, has an error of at most $nu/(1-nu)$ times the sum of the absolute values.

\paragraph{Residual and defects.}
They are computed with unevaluated sums of two double-precision numbers. The relative error of a sum of two such numbers is at most $3.1u^2$ and that of a product at most $9u^2$ \cite{JoldesMullerPopescu2017}. A quotient, computed with three corrections, then has an error below $12.2u^2$, and a square root one below $18.2u^2$. We count $10u^2$ for a sum or a product and twice this for the other two. So a sum of $n$ products has an error of at most $(1+10u^2)^{n+1}-1$ times the sum of the absolute values. The computation of $\mathcal N(\bar\BB)$ is the chain
\[
\bar\BB,\ \curl\bar\BB\ \to\ \curl\bar\BB\times\bar\BB\ \to\ \mathbf V[\bar\BB]\ \to\ \mathbf V[\bar\BB]\times\bar\BB\ \to\ \curl(\mathbf V[\bar\BB]\times\bar\BB),
\]
with products on a grid, everything else in the Fourier coefficients, and exact quadrature between the two. In every step the rule bounds the new error, and the old one is carried on: from the coefficients to the grid by the sum of its moduli, in a product by the sum of the moduli of the coefficients of the other factor, from the grid to the coefficients by Parseval's equation, and from the force to $\mathbf V$ by $(\sum_{\mathbf K}\norm{S_{\mathbf K}}_F^2)^{1/2}$. No step has more than $1000$ operations in a row. The defects are treated in the same way. The rounding errors are below $1.4\cdot10^{-15}$ in $\delta$ and below $3\cdot10^{-12}$ in the suprema of the columns of $\rho_R$ and $\rho_C$, which themselves are at most $2.6\cdot10^{-5}$.

\paragraph{Suprema over the cell.}
The coefficients of $\bar\BB$ and $\bar{\mathbf V}$ at a time $s$ are computed in the same arithmetic. Their values on the grid are three sums, over $l$, $n$ and $m$, in double precision. Let $n_*$ be the total number of terms of these sums plus $20$. Then the error of one component at one point is at most $2\sqrt2\,n_*u/(1-n_*u)$ times the sum of the moduli of the coefficients, and this is added to the values. That a matrix $M=\nabla\bar\BB$ or $\nabla\bar{\mathbf V}$ at a point has a norm below $c$ is proved by the signs of the three leading minors of $1-c^{-2}M^{\top}M$.

\paragraph{The matrices $S_{\mathbf K}$.}
Let $g=\Ra'k_h^2\abs{\mathbf K}^{-4}$, $q=\Omega'l\,\abs{\mathbf K}^{-1}$, $a=\abs{\mathbf K}^2$, $d=a-g$. Then
\[
\abs{S_{\mathbf K}}^{-2}=\frac{2(ad+q^2)^2}{a^2+d^2+2q^2+g\sqrt{(a+d)^2+4q^2}} .
\]
Only $d$ and $ad+q^2$ can suffer from cancellation, by a factor of at most $20$, so this formula has a relative error below $10^{-12}$. A library routine gave the values that we used. They agree with the formula up to $10^{-14}$, and we raised them by $10^{-9}$. The inverse matrices themselves agree with the explicit ones up to $5u$, and $100u$ is allowed for.

\paragraph{The matrices of $\mathcal A$.}
They are computed at $J+1$ equidistant points $s_t$ of the quarter period, with $J=26$ for the inner rows and $J=17$ for the others, and then decomposed into the frequencies $0,2,\dots,2J$. We measure the errors in the norm $\norm{\,\cdot\,\mathcal D^{-1}}_F$, with one exception that is named below. The proof needs only the operator norm, which is not larger. In an orthonormal basis the operator $x\mapsto2\curl(\mathbf V[\hat\BB,x]\times\hat\BB)$ is a product $-X^{\top}SX'$, where $S$ consists of the matrices $S_{\mathbf K}$, and the entries of $X$ and $X'$ are sums over at most eight triads of wave vectors. Let $e$ and $e'$ be the sums over the frequencies of the mean square norms of the harmonics of $\hat\BB$ and $\nabla\hat\BB$, each harmonic with the factor $2$ for its two signs. A basis function and its curl are at most $2$ and $2\abs{\mathbf K}$ in modulus, and $\abs{\mathbf K}^2\ge81$ for the flow. So
\[
\norm X_F\le p:=2e\Bigl(\sum_a\abs{\mathbf K_a}^2\Bigr)^{1/2},\qquad
\norm{SX'\mathcal D^{-1}}_F\le p':=\frac{\sigma_2}{81}\Bigl(\sum_b\frac{(2\abs{\mathbf K_b}e+2e')^2}{\abs{\mathbf K_b}^4}\Bigr)^{1/2},
\]
with the sums over the rows $a$ and the columns $b$ of the matrix. The errors at the points $s_t$ are at most $1440\,u\,pp'$ from the triads, $500\,u\,pp'$ from $S$, and $(n_V+2)\,u\,pp'$ from the product with $n_V\le15\,774$ flow modes. The errors from $\mathbf V[\hat\BB]$ are bounded in the same way and are smaller. The exception is the rounding of the coefficients of $\hat\BB(s_t)$: here we bound the change of $\mathcal A$ in the operator norm, by the sums of the moduli as in Section~\ref{sec:layer}. It is below $3\cdot10^{-8}$. Between the points the errors can grow: the value at $s$ that belongs to the computed harmonics is $\sum_tk(s-s_t)$ times the value at $s_t$, over the $2J+2$ points of half a period, with $k(s)=(2J+2)^{-1}\sum_{\abs j\le J}e^{2ijs}$. By the Cauchy--Schwarz inequality $\sum_t\abs{k(s-s_t)}\le(2J+1)^{1/2}$, and this factor is included. Storing the harmonics in single precision adds at most
\[
\bigl((J+3)\,2^{-24}+(11J+24)\,u\bigr)\,(1+2\sqrt2\,J)\,\max_t\norm{\mathcal A(s_t)\mathcal D^{-1}}_F ,
\]
for the inner rows with $u$ in the place of $2^{-24}$. The maximum over all points $s_t$ is taken from the stored harmonics. At the points $s_t$ these lack the frequencies $2J+2$, $3(2J+2)$ and so on; a bound for this part, found as in Section~\ref{sec:layer} for the omitted frequencies, and the storing error itself are added. Rounding and storing together are at most $\LayerRoundRows$ for the inner rows, $\LayerRoundBlock$ on $F$, and $\LayerRoundDown$ and $\LayerRoundUp$ for the two parts of the coupling. The numbers in Section~\ref{sec:layer} contain them.

\paragraph{The matrices $\Phi(s)$.}
From here on the stored harmonics are the definition of the matrices. For every matrix $X(s)$ that occurs on the way to $\Phi(s)$, with the diagonal scaling included, we carry two numbers that do not depend on $s$: a bound $[X]$ for $\norm{X(s)}_F$ and a bound $\epsilon(X)$ for its error. For a matrix that is evaluated from its $n_h$ harmonics, $X(s)=\sum_h(X_h\cos hs+X_h'\sin hs)$, these are
\[
[X]=\sum_hx_h,\qquad \epsilon(X)=\sum_h(5.4\,h+2n_h+24)\,u\,x_h,\qquad x_h=\bigl(\norm{X_h}_F^2+\norm{X_h'}_F^2\bigr)^{1/2}.
\]
Here $5.4h$ stands for the rounding of the argument $hs$ with $s\le\pi/2$, and $24$ contains $16$ for the library values of the cosine and sine. We compared these with values of $60$ digits at all points $s$ of the seven grids in use and for all frequencies up to $60$, which is the largest one here; the largest error was $0.71u$. For a product with the inner dimension $n$
\[
[XY]=[X][Y],\qquad\epsilon(XY)=[X]\,\epsilon(Y)+\epsilon(X)\,[Y]+(n+2)\,u\,[X][Y],
\]
and a sum or a multiplication of the entries adds $u$ times the size. For the scaled matrices of \eqref{eq:metric} and of the two parts of \eqref{eq:gain} this gives errors of at most $6\cdot10^{-8}$, $3\cdot10^{-6}$ and $3\cdot10^{-6}$ for all $s$, and of at most $10^{-11}$ for the matrix of the last inequality in \eqref{eq:gain}. The harmonics of $\Phi$ are sums over $120$ samples, which adds at most $125\,u\max_s\norm{\Phi(s)}_F$ to the errors $\epsilon$ of the samples. This changes each of the harmonics by at most $2\sqrt2\,\epsilon$, so the bound of $\sup\abs{f''}$ by at most $2\sqrt2\,\epsilon\sum_{j<120}(2j)^2$. All these errors, together with the loss between the points $s_i$, need little more than half of the number $\mu_1$.

\paragraph{Factorisations.}
If the Cholesky factorisation of a symmetric $N\times N$ matrix $X$ in double precision comes to its end, the smallest eigenvalue of $X$ is at least $-\frac{(N+2)u}{1-(N+2)u}\operatorname{tr}X$ \cite{Rump2006}. We lower the diagonal by $1.01$ times this number before. Here $N\le\LayerBlock$. That a symmetric matrix $X$ has a spectral norm of at most $c$ is proved by factorisations of $c-X$ and $c+X$. The norms for the nine shells of the coupling come from products $M^{\top}M$. The rounding errors of these products are below $10^{-7}$ times the squares of the norms, and the norms are raised by one percent.

\paragraph{The linear system.}
The number $\abs{C^{\top}R-1}$ comes from $400$ values of $s$ and the degree $102$. Its rounding error is below $10^{-10}$ by the rules for $[X]$ and $\epsilon(X)$, and it is added. The same rules give the errors of $\abs{\mathcal D^{-1}G\mathbf r_j}$ and $\mathbf r_j\cdot G\mathbf r_j$ in \eqref{eq:slip}. The inequality $b+Av<v$ holds in each line with a relative room that is far larger than $10^{-12}$, a bound for the rounding of the few sums and products of positive numbers in it.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{38}
\providecommand{\doi}[1]{doi: \texttt{#1}}

\bibitem{Larmor1919}
J.~Larmor.
\newblock How could a rotating body such as the {Sun} become a magnet?
\newblock \emph{Report of the British Association for the Advancement of
  Science}, pages 159--160, 1919.

\bibitem{Cowling1933}
T.~G. Cowling.
\newblock The magnetic field of sunspots.
\newblock \emph{Monthly Notices of the Royal Astronomical Society},
  94:\penalty0 39--48, 1933.
\newblock \doi{10.1093/mnras/94.1.39}.

\bibitem{NASEM2020}
National Academies of Sciences, Engineering, and Medicine.
\newblock \emph{A Vision for {NSF} {Earth} Sciences 2020--2030: {Earth} in Time}.
\newblock The National Academies Press, Washington, DC, 2020.
\newblock \doi{10.17226/25761}.

\bibitem{Herzenberg1958}
A.~Herzenberg.
\newblock Geomagnetic dynamos.
\newblock \emph{Philosophical Transactions of the Royal Society of London A},
  250:\penalty0 543--583, 1958.
\newblock \doi{10.1098/rsta.1958.0007}.

\bibitem{Backus1958}
G.~Backus.
\newblock A class of self-sustaining dissipative spherical dynamos.
\newblock \emph{Annals of Physics}, 4:\penalty0 372--447, 1958.
\newblock \doi{10.1016/0003-4916(58)90054-X}.

\bibitem{Roberts1970}
G.~O. Roberts.
\newblock Spatially periodic dynamos.
\newblock \emph{Philosophical Transactions of the Royal Society of London A},
  266:\penalty0 535--558, 1970.
\newblock \doi{10.1098/rsta.1970.0011}.

\bibitem{ChildressSoward1972}
S.~Childress and A.~M. Soward.
\newblock Convection-driven hydromagnetic dynamo.
\newblock \emph{Physical Review Letters}, 29:\penalty0 837--839, 1972.
\newblock \doi{10.1103/PhysRevLett.29.837}.

\bibitem{Soward1974}
A.~M. Soward.
\newblock A convection-driven dynamo {I}. {T}he weak field case.
\newblock \emph{Philosophical Transactions of the Royal Society of London A},
  275:\penalty0 611--646, 1974.
\newblock \doi{10.1098/rsta.1974.0003}.

\bibitem{GilmanMiller1981}
P.~A. Gilman and J.~Miller.
\newblock Dynamically consistent nonlinear dynamos driven by convection in a
  rotating spherical shell.
\newblock \emph{Astrophysical Journal Supplement Series}, 46:\penalty0
  211--238, 1981.
\newblock \doi{10.1086/190743}.

\bibitem{GlatzmaierRoberts1995}
G.~A. Glatzmaier and P.~H. Roberts.
\newblock A three-dimensional self-consistent computer simulation of a
  geomagnetic field reversal.
\newblock \emph{Nature}, 377:\penalty0 203--209, 1995.
\newblock \doi{10.1038/377203a0}.

\bibitem{MorinDormy2009}
V.~Morin and E.~Dormy.
\newblock The dynamo bifurcation in rotating spherical shells.
\newblock \emph{International Journal of Modern Physics B}, 23:\penalty0
  5467--5482, 2009.
\newblock \doi{10.1142/S021797920906378X}.

\bibitem{StellmachHansen2004}
S.~Stellmach and U.~Hansen.
\newblock Cartesian convection driven dynamos at low {Ekman} number.
\newblock \emph{Physical Review E}, 70:\penalty0 056312, 2004.
\newblock \doi{10.1103/PhysRevE.70.056312}.

\bibitem{CooperBushbyGuervilly2020}
R.~G. Cooper, P.~J. Bushby, and C.~Guervilly.
\newblock Subcritical dynamos in rapidly rotating planar convection.
\newblock \emph{Physical Review Fluids}, 5:\penalty0 113702, 2020.
\newblock \doi{10.1103/PhysRevFluids.5.113702}.

\bibitem{Christensen2001}
U.~R. Christensen, J.~Aubert, P.~Cardin, E.~Dormy, S.~Gibbons, G.~A.
  Glatzmaier, E.~Grote, Y.~Honkura, C.~Jones, M.~Kono, M.~Matsushima,
  A.~Sakuraba, F.~Takahashi, A.~Tilgner, J.~Wicht, and K.~Zhang.
\newblock A numerical dynamo benchmark.
\newblock \emph{Physics of the Earth and Planetary Interiors}, 128:\penalty0
  25--34, 2001.
\newblock \doi{10.1016/S0031-9201(01)00275-8}.
\newblock Erratum: \textbf{172}, 356 (2009), \doi{10.1016/j.pepi.2008.09.014}.

\bibitem{Skene2025}
C.~S. Skene, F.~Marcotte, and S.~M. Tobias.
\newblock On nonlinear transitions, minimal seeds and exact solutions for the
  geodynamo.
\newblock \emph{Journal of Fluid Mechanics}, 1021:\penalty0 A37, 2025.
\newblock \doi{10.1017/jfm.2025.10639}.

\bibitem{Anonymous2026}
{Anonymous}.
\newblock A stable convective dynamo in a rapidly rotating layer, and its
  growth from a weak magnetic field.
\newblock Zenodo preprint, \doi{10.5281/zenodo.25756562}, 2026.

\bibitem{Dilker2026}
K.~Dilker.
\newblock A self-sustained magnetic field in a rotating layer heated from
  below: a proposed computer-assisted proof at one set of parameters.
\newblock Zenodo preprint, \doi{10.5281/zenodo.25737848}, 2026.

\bibitem{NakaoWatanabe2003}
M.~T. Nakao, Y.~Watanabe, N.~Yamamoto, and T.~Nishida.
\newblock Some computer assisted proofs for solutions of the heat convection
  problems.
\newblock \emph{Reliable Computing}, 9:\penalty0 359--372, 2003.
\newblock \doi{10.1023/A:1025179130399}.

\bibitem{BergBreden2021}
J.~B. van~den Berg, M.~Breden, J.-P. Lessard, and L.~van Veen.
\newblock Spontaneous periodic orbits in the {Navier--Stokes} flow.
\newblock \emph{Journal of Nonlinear Science}, 31:\penalty0 41, 2021.
\newblock \doi{10.1007/s00332-021-09695-4}.

\bibitem{ChossatKrupa1999}
P.~Chossat, M.~Krupa, I.~Melbourne, and A.~Scheel.
\newblock Magnetic dynamos in rotating convection---a dynamical systems
  approach.
\newblock \emph{Dynamics of Continuous, Discrete and Impulsive Systems},
  5:\penalty0 327--340, 1999.

\bibitem{BoschVivancos1999}
I.~Bosch-Vivancos, P.~Chossat, and P.~Laure.
\newblock Symmetry-breaking convective dynamos in spherical shells.
\newblock \emph{Journal of Nonlinear Science}, 9:\penalty0 169--196, 1999.
\newblock \doi{10.1007/s003329900068}.

\bibitem{ChossatArmbruster2003}
P.~Chossat and D.~Armbruster.
\newblock Dynamics of polar reversals in spherical dynamos.
\newblock \emph{Proceedings of the Royal Society of London A}, 459:\penalty0
  577--596, 2003.
\newblock \doi{10.1098/rspa.2002.1025}.

\bibitem{GerardVaret2005}
D.~G\'erard-Varet.
\newblock Oscillating solutions of incompressible magnetohydrodynamics and
  dynamo effect.
\newblock \emph{SIAM Journal on Mathematical Analysis}, 37:\penalty0 815--840,
  2005.
\newblock \doi{10.1137/S0036141004444603}.

\bibitem{GerardVaretRousset2007}
D.~G\'erard-Varet and F.~Rousset.
\newblock Shear layer solutions of incompressible {MHD} and dynamo effect.
\newblock \emph{Annales de l'Institut Henri Poincar\'e C, Analyse non
  lin\'eaire}, 24:\penalty0 677--710, 2007.
\newblock \doi{10.1016/j.anihpc.2006.04.005}.

\bibitem{Bouya2013}
I.~Bouya.
\newblock Instability of the forced magnetohydrodynamics system at small
  {Reynolds} number.
\newblock \emph{SIAM Journal on Mathematical Analysis}, 45:\penalty0 307--323,
  2013.
\newblock \doi{10.1137/110854655}.

\bibitem{NavarroVillringer2026}
V.~Navarro-Fern\'andez and D.~Villringer.
\newblock Nonlinear instability for the {3D} {MHD} equations around the
  {Taylor--Couette} flow.
\newblock \emph{Nonlinearity}, 39:\penalty0 055009, 2026.
\newblock \doi{10.1088/1361-6544/ae65fc}.

\bibitem{Galdi2011}
G.~P. Galdi.
\newblock \emph{An Introduction to the Mathematical Theory of the
  {Navier--Stokes} Equations}.
\newblock Springer, 2nd edition, 2011.

\bibitem{Talenti1976}
G.~Talenti.
\newblock Best constant in {Sobolev} inequality.
\newblock \emph{Annali di Matematica Pura ed Applicata}, 110:\penalty0
  353--372, 1976.
\newblock \doi{10.1007/BF02418013}.

\bibitem{Rump2006}
S.~M. Rump.
\newblock Verification of positive definiteness.
\newblock \emph{BIT Numerical Mathematics}, 46:\penalty0 433--452, 2006.
\newblock \doi{10.1007/s10543-006-0056-1}.

\bibitem{Rump2010}
S.~M. Rump.
\newblock Verification methods: rigorous results using floating-point
  arithmetic.
\newblock \emph{Acta Numerica}, 19:\penalty0 287--449, 2010.
\newblock \doi{10.1017/S096249291000005X}.

\bibitem{Johansson2017}
F.~Johansson.
\newblock Arb: efficient arbitrary-precision midpoint-radius interval
  arithmetic.
\newblock \emph{IEEE Transactions on Computers}, 66:\penalty0 1281--1292, 2017.
\newblock \doi{10.1109/TC.2017.2690633}.

\bibitem{Higham2002}
N.~J. Higham.
\newblock \emph{Accuracy and Stability of Numerical Algorithms}.
\newblock SIAM, 2nd edition, 2002.

\bibitem{Chandrasekhar1961}
S.~Chandrasekhar.
\newblock \emph{Hydrodynamic and Hydromagnetic Stability}.
\newblock Clarendon Press, Oxford, 1961.

\bibitem{GaldiStraughan1985}
G.~P. Galdi and B.~Straughan.
\newblock Exchange of stabilities, symmetry, and nonlinear stability.
\newblock \emph{Archive for Rational Mechanics and Analysis}, 89:\penalty0
  211--228, 1985.
\newblock \doi{10.1007/BF00276872}.

\bibitem{Veronis1959}
G.~Veronis.
\newblock Cellular convection with finite amplitude in a rotating fluid.
\newblock \emph{Journal of Fluid Mechanics}, 5:\penalty0 401--435, 1959.
\newblock \doi{10.1017/S0022112059000283}.

\bibitem{JoldesMullerPopescu2017}
M.~Joldes, J.-M. Muller, and V.~Popescu.
\newblock Tight and rigorous error bounds for basic building blocks of
  double-word arithmetic.
\newblock \emph{ACM Transactions on Mathematical Software}, 44\penalty0
  (2):\penalty0 15:1--15:27, 2017.
\newblock \doi{10.1145/3121432}.

\bibitem{EhlichZeller1964}
H.~Ehlich and K.~Zeller.
\newblock Schwankung von {P}olynomen zwischen {G}itterpunkten.
\newblock \emph{Math. Z.}, 86:\penalty0 41--44, 1964.
\newblock \doi{10.1007/BF01111276}.

\bibitem{OgitaRumpOishi2005}
T.~Ogita, S.~M. Rump, and S.~Oishi.
\newblock Accurate sum and dot product.
\newblock \emph{SIAM Journal on Scientific Computing}, 26:\penalty0 1955--1988,
  2005.
\newblock \doi{10.1137/030601818}.

\end{thebibliography}
\end{document}